\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.25in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=green!40!black,
  urlcolor=blue!45!black,
  bookmarksnumbered=true,
  pdfusetitle
]{hyperref}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}

\newcommand{\sI}{\mathsf{I}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\otp}{\operatorname{otp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sort}{\operatorname{sort}}
\newcommand{\Real}{\operatorname{Real}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\NonConst}{\operatorname{NonConst}}
\newcommand{\BindL}{\operatorname{Bind}_L}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SR}{\operatorname{SR}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ep}{\exists^+}

\title[Existential-Positive Sparsification]{Existential-Positive Sparsification of Partially Reflexive Monadically Dependent Graph Classes}

\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{\today}

\begin{document}

\begin{abstract}
We settle affirmatively the Existential Positive Sparsification Conjecture of M\"ahlmann and Siebertz (\href{https://arxiv.org/abs/2601.15890}{\texttt{arXiv:2601.15890}}, Conjecture~1.6) and establish a five-way characterization for finite partially reflexive graph classes: a class $\cC$ is semi-ladder-free, irreflexive-clique-free, and monadically dependent if and only if no existential-positive ($\ep$) formula has the monadic non-equality-property on $\cC$, if and only if $\cC$ is an $\ep$-transduction of a nowhere dense class of simple, reflexive, or partially reflexive graphs. A single fixed non-copying, symmetric, equality-free, negation-free $\ep$-interpretation recovers $\cC$ identically from a nowhere dense simple host class and its reflexive closure. Consequently, we strengthen M\"ahlmann and Siebertz's preservation theorem to include irreflexive-clique-freeness, and show that every co-matching-free monadically stable simple graph class is structurally nowhere dense, reducing the Sparsification Conjecture to first-order transducibility from such classes. Both forward sparsification and the converse refutation use only finite hypergraph Ramsey's theorem, a single-threshold $2$-level positive CNF poset, and a $4$-sort height-colored host graph.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

First-order (FO) transductions organize graph classes into a logical hierarchy whose sparse core consists of the \emph{nowhere dense} classes of Ne\v{s}et\v{r}il and Ossona de Mendez~\cite{NOdM12} and whose dense boundary is \emph{monadic dependence}. Within monadic dependence, the half-graph-free fragment coincides with \emph{monadic stability}~\cite{BS85,NOdMPRS21}, and the \emph{Sparsification Conjecture} of Ossona de Mendez~\cite{OdM21} and Pilipczuk~\cite{Pil25} predicts that every monadically stable class of graphs is \emph{structurally nowhere dense}, that is, an FO-transduction of a nowhere dense class.

Refining this landscape, M\"ahlmann and Siebertz~\cite{MS26} studied the \emph{semi-ladder-free} (half-graph-free and co-matching-free~\cite{FPST19}) fragment of monadic dependence through the lens of \emph{existential-positive} ($\ep$) transductions. They proposed the \emph{Existential Positive Sparsification Conjecture}~\cite[Conjecture~1.6]{MS26}, asserting that every semi-ladder-free, monadically dependent class of finite reflexive graphs is an $\ep$-transduction of a nowhere dense class of reflexive graphs. They proved the converse preservation of semi-ladder-freeness and monadic dependence~\cite[Theorem~1.8]{MS26}, characterized the semi-ladder-free fragment via the monadic non-equality-property~\cite[Theorems~1.11--1.12]{MS26}, and confirmed the conjecture in all special cases where general sparsification was known~\cite[Theorem~1.10]{MS26} (bounded shrub-depth, linear clique-width, clique-width, twin-width, and merge-width), where sparsified preimages can be realized as subgraphs via width decompositions.

In the general nowhere dense regime, subgraph decompositions are unavailable and standard model-theoretic routes invoke infinite models, compactness, or indiscernible dichotomies. We overcome this barrier using only two finite Ramsey tools (\S\ref{sec:ramsey}). For any $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free monadically dependent class $\cC$, we first build an equality-free $2$-level positive CNF $\theta(y;\bar{z})$ whose $k^*$-realizable subsets at a \emph{single} finite threshold $k^*$ form a bounded-height poset $\cS(G)$, and prove one downward-induction Family Lemma unifying all four biclique bounds on its Hasse relations (\S\ref{sec:poset}). We then assemble a fixed $4$-sort auxiliary simple host graph $H_{\mathrm{simp}}(G)$ and prove directly that $\cH_{\mathrm{simp}}:=\{H_{\mathrm{simp}}(G):G\in\cC\}$ is nowhere dense via an elementary finite no-coding lemma and a bounded-length subdivision pullback (\S\ref{sec:host}). Finally, we give an independent finite Ramsey refutation of the monadic non-equality-property on $\ep$-transductions of arbitrary nowhere dense classes via conjunctive homomorphism patterns and $4$-tuple Ramsey with top-padding, and close the five-way equivalence cycle by height-coloring $H_{\mathrm{simp}}(G)$ so a single equality-free, negation-free $\ep$-interpretation recovers $\cC$ identically from both $\cH_{\mathrm{simp}}$ and its reflexive closure (\S\ref{sec:converse}).

\subsection*{Conventions and notation}
All graphs are finite. For standard terminology on $\Sigma$-expansions $\Gamma_\Sigma(G)$, simple interpretations $\sI=(\nu,\eta)$, non-copying FO- and $\ep$-transductions $\sT=\sI\circ\Gamma_\Sigma$, monadic dependence and stability, the monadic non-equality-property (MNEP), semi-induced half-graphs $H_t$ and co-matchings $\overline{M}_t$ (and semi-ladder-freeness), and depth-$r$ shallow minors, we follow M\"ahlmann and Siebertz~\cite[\S\S1--2]{MS26} and Ne\v{s}et\v{r}il and Ossona de Mendez~\cite{NOdM12}. We pin only our local conventions.

A \emph{partially reflexive undirected graph} (simply a \emph{graph}) is a pair $G=(V(G),E_G)$ with finite vertex set $V(G)$ and symmetric relation $E_G\subseteq V(G)^2$. We write $N_G(u):=\{w\in V(G):E_G(u,w)\}$, $[m]:=\{1,\dots,m\}$ (with $0\notin[m]$), and $[a,b]:=\{a,\dots,b\}$, and denote the reflexive closure and underlying simple (irreflexive) graph of $G$ by
\begin{align*}
  G^{\mathrm{refl}} &:= \bigl(V(G),\, E_G \cup \{(v,v):v\in V(G)\}\bigr), \\
  G^{\mathrm{simp}} &:= \bigl(V(G),\, E_G \setminus \{(v,v):v\in V(G)\}\bigr).
\end{align*}
For $c\ge 1$, an \emph{induced irreflexive clique $K_c^{\mathrm{irrefl}}$} consists of vertices $v_1,\dots,v_c\in V(G)$ such that $E_G(v_i,v_j)$ holds if and only if $i\neq j$ on $[c]$; thus excluding $K_1^{\mathrm{irrefl}}$ is equivalent to reflexivity, and a class is \emph{irreflexive-clique-free} if it excludes $K_{c_0}^{\mathrm{irrefl}}$ for some fixed $c_0\ge 1$.

An $\ep$-formula is \emph{equality-free} if it omits equality atoms $u=v$. A class $\cD$ of partially reflexive graphs is \emph{nowhere dense} if for every $r\ge 0$ some integer $M(r)$ prevents $K_{M(r)}$ from occurring as a depth-$r$ minor of $H^{\mathrm{simp}}$ for any $H\in\cD$. Allowing $c$-copying FO-transductions yields the identical notions of monadic dependence, monadic stability, and structural nowhere denseness, and Theorem~\ref{thm:mnep-refute} extends directly to $c$-copying $\ep$-transductions by pigeonholing copy profiles.

\begin{theorem}[5-Way Characterization of $\ep$-Sparsification]\label{thm:main}
For every class $\cC$ of finite partially reflexive undirected graphs, the following five statements are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
  \item $\cC$ is semi-ladder-free, irreflexive-clique-free, and monadically dependent.
  \item No $\ep$-formula has the monadic non-equality-property on $\cC$.
  \item $\cC$ is an $\ep$-transduction of a nowhere dense class of irreflexive (simple) undirected graphs via a non-copying, symmetric $\ep$-interpretation using neither equality nor negation.
  \item $\cC$ is an $\ep$-transduction of a nowhere dense class of reflexive undirected graphs via a non-copying, symmetric $\ep$-interpretation using neither equality nor negation.
  \item $\cC$ is an $\ep$-transduction of a nowhere dense class of partially reflexive undirected graphs.
\end{enumerate}
Moreover, when \textup{(1)}--\textup{(5)} hold, there exist a single nowhere dense class $\cH_{\mathrm{simp}}$ of simple undirected graphs and a single fixed non-copying, symmetric, equality-free, negation-free $\ep$-interpretation $(\nu,\eta)$ witnessing~\textup{(3)} on $\cH_{\mathrm{simp}}$ and~\textup{(4)} simultaneously on its reflexive closure $\cH_{\mathrm{simp}}^{\mathrm{refl}}:=\{H^{\mathrm{refl}}:H\in\cH_{\mathrm{simp}}\}$.
\end{theorem}

M\"ahlmann and Siebertz~\cite[Theorem~1.12]{MS26} previously established the equivalence $(1)\Leftrightarrow(2)$ in Theorem~\ref{thm:main} via subflip-flatness and a positive normal form; our proof derives $(5)\Rightarrow(2)$ directly by finite Ramsey theory and closes the full cycle via $(1)\Rightarrow(3),(4)$. In particular, direction $(5)\Rightarrow(1)$ strengthens M\"ahlmann and Siebertz's preservation theorem~\cite[Theorem~1.8]{MS26} by adding irreflexive-clique-freeness for arbitrary partially reflexive classes. Specializing to reflexive classes ($c_0=1$) and passing to reflexive closures of simple graphs yields two immediate corollaries.

\begin{corollary}[Existential Positive Sparsification Conjecture; M\"ahlmann--Siebertz~{\cite[Conjecture~1.6]{MS26}}]\label{cor:ep-conj}
For every class $\cC$ of finite reflexive undirected graphs, the following are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
  \item $\cC$ is semi-ladder-free and monadically dependent;
  \item $\cC$ is an $\ep$-transduction of a nowhere dense class of reflexive graphs;
  \item $\cC$ is an $\ep$-transduction of a nowhere dense class of irreflexive (simple) graphs;
  \item $\cC$ is an $\ep$-transduction of a nowhere dense class of partially reflexive graphs.
\end{enumerate}
\end{corollary}

\begin{corollary}[Co-Matching-Free Sparsification and Pilipczuk~{\cite[Conjecture~3]{Pil25}}]\label{cor:cf-sc}
Every co-matching-free monadically stable class $\cC_{\mathrm{simp}}$ of finite simple undirected graphs is structurally nowhere dense (via a non-copying FO-transduction). Consequently, the Sparsification Conjecture~\cite{OdM21,Pil25} holds if and only if every monadically stable class of simple graphs is FO-transducible from a co-matching-free monadically stable class of simple graphs.
\end{corollary}

\begin{remark}[Elementary self-containedness and formal verification]\label{rem:scope}
Forward sparsification ($(1)\Rightarrow(3),(4)$ and Corollary~\ref{cor:cf-sc}) and the converse MNEP refutation ($(5)\Rightarrow(2)$, Theorem~\ref{thm:mnep-refute}) use \emph{only} finite hypergraph Ramsey's theorem~\cite{Ram30}. Direction $(5)\Rightarrow(1)$ invokes Adler and Adler~\cite{AA14} (nowhere dense simple classes are monadically dependent), and $(2)\Rightarrow(1)$ invokes M\"ahlmann and Siebertz~\cite[Corollary~7.3]{MS26} in one line solely for monadic dependence. The companion computer-checked Lean formalization verifies Conjecture~1.6 of M\"ahlmann and Siebertz~\cite{MS26} (Corollary~\ref{cor:ep-conj}, $(1)\Rightarrow(2)$) together with the general partially reflexive forward direction $(1)\Rightarrow(4)$ on the reflexive host class using only standard axioms; the simultaneous irreflexive-host instantiation $(1)\Rightarrow(3)$, the elementary MNEP refutation (Theorem~\ref{thm:mnep-refute}), the converse implications of Theorem~\ref{thm:main}, and Corollary~\ref{cor:cf-sc} are established in prose below.
\end{remark}

\section{Finite Ramsey Preliminaries}\label{sec:ramsey}

For integers $r,C,M\ge 1$, let $R^{(r)}_C(M)$ denote the least integer $N$ such that every $C$-coloring of $\binom{[N]}{r}$ admits a monochromatic $M$-subset~\cite{Ram30}, writing $R_C(M):=R^{(2)}_C(M)$. For a linear order $(I,<)$ and $\bar{a}=(a_1,\dots,a_\ell)\in I^\ell$, let $\otp(\bar{a})$ denote its order type, represented by the unique surjection $\pi:[\ell]\to[p]$ ($1\le p\le\ell$) satisfying $a_s=u_{\pi(s)}$ where $u_1<\dots<u_p$ are the distinct entries of $\bar{a}$.

\begin{lemma}[Multi-Dimensional Bipartite Ramsey]\label{lem:bip-ramsey}
For integers $c,\ell,m\ge 1$, set
\[
  N := R_{\mathrm{bip}}(m;c,\ell) := R^{(2\ell)}_{c^{\ell^{2\ell}}}(2m+2\ell).
\]
For any linear orders $(I,<)$ and $(J,<)$ of size $N$ and any $f:I^\ell\times J^\ell\to[c]$, there exist subsets $I'\subseteq I$ and $J'\subseteq J$ of size $m$ on which $f(\bar{a},\bar{b})$ depends solely on $(\otp(\bar{a}),\otp(\bar{b}))$.
\end{lemma}

\begin{proof}
Write $I=\{i_1<\dots<i_N\}$ and $J=\{j_1<\dots<j_N\}$, and let $\cP_\ell$ be the set of surjections $\pi:[\ell]\to[p]$ ($1\le p\le\ell$), so $|\cP_\ell|\le\ell^\ell$. Color each $S=\{s_1<\dots<s_{2\ell}\}\in\binom{[N]}{2\ell}$ by $\chi(S)\in[c]^{\cP_\ell\times\cP_\ell}$ whose $(\pi,\sigma)$-entry ($\operatorname{im}(\pi)=[p]$, $\operatorname{im}(\sigma)=[q]$) is
\[
  f\bigl((i_{s_{\pi(1)}},\dots,i_{s_{\pi(\ell)}}),\,(j_{s_{2\ell-q+\sigma(1)}},\dots,j_{s_{2\ell-q+\sigma(\ell)}})\bigr).
\]
Extract a $\chi$-monochromatic subset $H=\{h_1<\dots<h_{2m+2\ell}\}\subseteq[N]$ and set $I':=\{i_{h_1},\dots,i_{h_m}\}$ and $J':=\{j_{h_{m+2\ell+1}},\dots,j_{h_{2m+2\ell}}\}$. Any $\bar{a}\in(I')^\ell$ (distinct indices $u_1<\dots<u_p$, surjection $\pi$) and $\bar{b}\in(J')^\ell$ (distinct indices $v_1<\dots<v_q$, surjection $\sigma$) satisfy $0\le 2\ell-p-q\le 2\ell-2$, so padding $(u_1,\dots,u_p)$ and $(v_1,\dots,v_q)$ with $h_{m+1},\dots,h_{m+2\ell-p-q}$ forms $S\in\binom{H}{2\ell}$ whose $\chi(S)_{(\pi,\sigma)}$-entry equals $f(\bar{a},\bar{b})$.
\end{proof}

We next record a quantitative self-contained version of the bipartite distinct-fiber dichotomy of Ding, Oporowski, Oxley, and Vertigan~\cite{DOOV96}.

\begin{lemma}[Quantitative Bipartite Fiber Dichotomy; {\cite{DOOV96}}]\label{lem:fiber-dichotomy}
For $N\ge 1$, set $T:=R_4(N+1)$. Whenever $R\subseteq A\times B$ satisfies $|A|\ge 2^T$ and has pairwise distinct fibers $N_R(a):=\{b\in B:R(a,b)\}$ ($a\in A$), there exist $a_1,\dots,a_N\in A$, $b_1,\dots,b_N\in B$, and ${\sim}\in\{=,\neq,\le,>\}$ such that $R(a_i,b_j)$ holds if and only if $i\sim j$ for all $i,j\in[N]$.
\end{lemma}

\begin{proof}
Set $A_0:=A$. For $r=1,\dots,T$: since $|A_{r-1}|\ge 2^{T-r+1}\ge 2$, choose $b_r\in B$ splitting $A_{r-1}$ into nonempty $A_{r-1}^+:=\{a\in A_{r-1}:R(a,b_r)\}$ and $A_{r-1}\setminus A_{r-1}^+$; let $A_r$ be the larger half ($|A_r|\ge 2^{T-r}$), pick $a_r$ from the other half, and set $\varepsilon_r:=\ind[R(a_r,b_r)]$. For $1\le r<s\le T$, $a_s\in A_r$ forces $\ind[R(a_s,b_r)]=1-\varepsilon_r$. Coloring $\{r<s\}\in\binom{[T]}{2}$ by $(\varepsilon_r,\ind[R(a_r,b_s)])\in\{0,1\}^2$ yields $r_1<\dots<r_{N+1}$ of constant color $(\varepsilon,\delta)$. Keeping $r_1,\dots,r_N$ (using $r_{N+1}$ to pin $\varepsilon_{r_N}=\varepsilon$) gives $=,\neq,\le,>$ for $(\varepsilon,\delta)=(1,0),(0,1),(1,1),(0,0)$, respectively.
\end{proof}

\section{The Equality-Free CNF Poset and Single-Threshold Biclique Bounds}\label{sec:poset}

Fix forbidden sizes $t_0,c_0\ge 1$. To work freely with arbitrary vertex sequences without tracking vertex collisions, we first lift the disjoint semi-induced prohibitions using the obstruction thresholds
\begin{equation}\label{eq:obstruction-thresholds}
  L := 3t_0 - 1, \qquad
  M_{\mathrm{neq}} := 2t_0 + c_0 - 2, \qquad
  N_0 := R_2\bigl(\max(L+1,\,M_{\mathrm{neq}})\bigr),
\end{equation}
which satisfy $L\ge 2$, $M_{\mathrm{neq}}\ge 1$, and $N_0\ge\max(M_{\mathrm{neq}},6)$ for all $t_0,c_0\ge 1$.

\begin{lemma}[Arbitrary-Tuple Obstruction Bounds]\label{lem:tuple-bounds}
In every $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free graph $G$:
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
  \item no $a_1,\dots,a_L,b_1,\dots,b_L\in V(G)$ satisfy $E_G(a_i,b_j)$ if and only if $i\le j$ on $[L]$;
  \item no $u_1,\dots,u_{M_{\mathrm{neq}}},v_1,\dots,v_{M_{\mathrm{neq}}}\in V(G)$ satisfy $E_G(u_i,v_j)$ if and only if $i\neq j$ on $[M_{\mathrm{neq}}]$;
  \item no $u_1,\dots,u_{N_0},v_1,\dots,v_{N_0}\in V(G)$ satisfy $\neg E_G(u_i,v_i)$ for all $i\in[N_0]$ and $E_G(u_j,v_i)$ for all $1\le i<j\le N_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), suppose $E_G(a_i,b_j)$ holds if and only if $i\le j$ on $[L]$. All $a_i$ are distinct because $E_G(a_i,b_i)$ and $\neg E_G(a_{i'},b_i)$ hold whenever $i<i'$, and all $b_j$ are distinct because $\neg E_G(a_{j'},b_j)$ and $E_G(a_{j'},b_{j'})$ hold whenever $j<j'$. At most one $i\in[L]$ satisfies $a_i=b_i$: if $a_i=b_i$ and $a_{i'}=b_{i'}$ for some $i<i'$, then $E_G(a_i,b_{i'})$ would imply $E_G(a_{i'},b_i)$ by symmetry, contradicting $i<i'$. Hence $J:=\{i\in[L]:a_i\neq b_i\}$ has size $|J|\ge 3t_0-2$. Placing an undirected edge $\{i,j\}$ on $J$ whenever $a_i=b_j$ or $a_j=b_i$ yields a graph of maximum degree at most $2$, which is $3$-colorable; an independent set $I\subseteq J$ of size $\lceil(3t_0-2)/3\rceil=t_0$ then gives disjoint sides $\{a_i:i\in I\}$ and $\{b_j:j\in I\}$ semi-inducing $H_{t_0}$, a contradiction.

For (2), suppose $E_G(u_i,v_j)$ holds if and only if $i\neq j$ on $[M_{\mathrm{neq}}]$. Then all $u_i$ are distinct and all $v_j$ are distinct. On $I_{\mathrm{eq}}:=\{i\in[M_{\mathrm{neq}}]:u_i=v_i\}$, the vertices $\{u_i:i\in I_{\mathrm{eq}}\}$ induce $K_{|I_{\mathrm{eq}}|}^{\mathrm{irrefl}}$, so $|I_{\mathrm{eq}}|\le c_0-1$ and $J:=[M_{\mathrm{neq}}]\setminus I_{\mathrm{eq}}$ has size $|J|\ge 2t_0-1$.

Direct an arc $i\to j$ on $J$ whenever $u_i=v_j$. Every vertex in $J$ has out-degree and in-degree at most $1$, and there is no directed $2$-path $i\to j\to k$ with $i\neq k$: if $u_i=v_j$ and $u_j=v_k$, then $E_G(u_i,v_k)$ holds (as $i\neq k$), so $E_G(v_j,u_j)$ holds by symmetry, contradicting $\neg E_G(u_j,v_j)$. Every underlying connected component on $J$ therefore has at most $2$ vertices and is $2$-colorable, yielding an independent set $I\subseteq J$ of size $\lceil(2t_0-1)/2\rceil=t_0$ semi-inducing $\overline{M}_{t_0}$, a contradiction.

For (3), set $m:=\max(L+1,M_{\mathrm{neq}})$ as in~\eqref{eq:obstruction-thresholds} and $2$-color each pair $\{i<j\}\in\binom{[N_0]}{2}$ by $\ind[E_G(u_i,v_j)]$. A $1$-monochromatic sequence $i_1<\dots<i_m$ satisfies $E_G(u_{i_r},v_{i_s})$ if and only if $r\neq s$, contradicting~(2); a $0$-monochromatic sequence $i_1<\dots<i_m$ satisfies $E_G(v_{i_p},u_{i_{q+1}})$ if and only if $p\le q$ on $[L]$, contradicting~(1).
\end{proof}

Even though $H_{t_0}$-freeness already bounds VC-dimension strictly below $L$, a semi-ladder-free graph can still be dense with unbounded degree and large bicliques, so $G$ itself is far from sparse, width-based subgraph sparsification is unavailable in general, and single neighborhoods cannot isolate its edges. Instead, we factor edges through a poset of locally realizable common cores definable by finite intersections of bounded unions of neighborhoods: $H_{t_0}$-freeness caps each greedy disjunctive clause at width $L-1$ and Ramsey's theorem caps the clause count at $Q_0-1<Q_0$ (while Lemma~\ref{lem:theta-props}(2) absorbs the full vertex set $V(G)$ so no equality atoms are needed), and $k$-realizability filters to sets locally indistinguishable on every subset of size at most $k$ from at least $k$ actual vertex neighborhoods, supplying matching and rarity in Lemma~\ref{lem:family} as well as edge pullbacks in Corollary~\ref{cor:matching} and Lemma~\ref{lem:no-coding}.

Accordingly, define the CNF clause count $Q_0$, parameter arity $K$, induction potential cap $M_{\max}$, off-diagonal ladder bound $L_\theta$, and chain-height bound $d$ by
\begin{align*}
  Q_0 &:= R_{L-1}(L+1) - 1, & K &:= (L-1)Q_0, & M_{\max} &:= (Q_0-1)(L-1), \\
  L_\theta &:= R_{Q_0}\bigl(R_{L-1}(2L)\bigr), & d &:= L_\theta - 1,
\end{align*}
noting that $Q_0\ge R_1(3)-1=2$, $K\ge 2$, $M_{\max}\ge 1$, $L_\theta\ge 2L\ge 4$, and $d\ge 3$. For $\bar{z}=(z_{r,i})_{r\in[Q_0],\,i\in[L-1]}\in V(G)^K$ and $k\ge 1$, set
\begin{align}
  \theta(y;\bar{z}) &:\equiv \bigwedge_{r=1}^{Q_0}\bigvee_{i=1}^{L-1} E_G(z_{r,i},y), \label{eq:theta-def}\\
  \sigma_k(\bar{z}) &:\equiv \exists y\,\theta(y;\bar{z}) \;\wedge\; \forall y_1\dots\forall y_k\,\exists^{\ge k} a\in V(G)\,\bigwedge_{s=1}^k\bigl(E_G(a,y_s)\leftrightarrow\theta(y_s;\bar{z})\bigr), \label{eq:sigma-def}\\
  \bar{z}\sim_\theta\bar{z}' &:\equiv \forall y\,\bigl(\theta(y;\bar{z})\leftrightarrow\theta(y;\bar{z}')\bigr). \nonumber
\end{align}
For $X\subseteq V(G)$, we write $\Real_k(X)$ when $X\neq\emptyset$ and for every $Y\subseteq V(G)$ with $1\le |Y|\le k$ at least $k$ vertices $a\in V(G)$ satisfy $N_G(a)\cap Y = X\cap Y$. Thus $G\models\sigma_k(\bar{z})$ in~\eqref{eq:sigma-def} holds if and only if $\Real_k(\theta(G;\bar{z}))$ holds for $\theta$ in~\eqref{eq:theta-def}, and $\Real_k(X)$ implies $\Real_{k'}(X)$ for every $k'\le k$. Set $\cS^{(k)}(G):=\{\theta(G;\bar{z}):\bar{z}\in V(G)^K,\,G\models\sigma_k(\bar{z})\}$.

The next lemma bounds the chain height of $\theta$-definable sets and shows that $\Real_k(V(G))$ forces $V(G)$ itself into $\cS^{(k)}(G)$, which keeps $\theta$ equality-free at the $r=0$ base case of Lemma~\ref{lem:family}.

\begin{lemma}[Off-Diagonal Ladder Index, Chain Height, and Universal-Set Representability]\label{lem:theta-props}
Let $G$ be any $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free graph.
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
  \item No $\bar{z}^{(1)},\dots,\bar{z}^{(L_\theta)}\in V(G)^K$ and $y_1,\dots,y_{L_\theta}\in V(G)$ satisfy $\theta(y_j;\bar{z}^{(i)})$ for all $1\le i<j\le L_\theta$ and $\neg\theta(y_j;\bar{z}^{(i)})$ for all $1\le j<i\le L_\theta$, nor with $<$ and $>$ swapped (regardless of the diagonal $i=j$). Consequently, every strict inclusion chain $\emptyset\neq X_1\subsetneq\dots\subsetneq X_h$ of $\theta$-definable subsets of $V(G)$ satisfies $h\le d$.
  \item For every $k\ge L$, if $\Real_k(V(G))$ holds, then $V(G)=\bigcup_{i=1}^p N_G(a_i)$ for some $p\in[L-1]$ and vertices $a_1,\dots,a_p\in V(G)$, and hence $V(G)\in\cS^{(k)}(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), reversing $i\mapsto L_\theta+1-i$ on parameters and points simultaneously reduces the swapped pattern to the first. Assuming the first, color each pair $1\le j<i\le L_\theta$ by the least $r\in[Q_0]$ such that $\neg E_G(z^{(i)}_{r,s},y_j)$ holds for every $s\in[L-1]$; Ramsey's theorem extracts indices $i_1<\dots<i_M$ ($M=R_{L-1}(2L)$) monochromatic in some $r^*$. Next, color each pair $1\le u<w\le M$ by the least $s\in[L-1]$ with $E_G(z^{(i_u)}_{r^*,s},y_{i_w})$ to extract $u_1<\dots<u_{2L}$ monochromatic in some $s^*$. Because $2p-1\neq 2q$, the vertices $a'_p:=z^{(i_{u_{2p-1}})}_{r^*,s^*}$ and $b'_q:=y_{i_{u_{2q}}}$ ($p,q\in[L]$) never inspect the diagonal; hence $E_G(a'_p,b'_q)$ holds if and only if $2p-1<2q$, that is, if and only if $p\le q$, contradicting Lemma~\ref{lem:tuple-bounds}(1).

To deduce the chain-height bound, let $\emptyset\neq X_1\subsetneq\dots\subsetneq X_h$ be a strict chain of $\theta$-definable subsets of $V(G)$. Choosing $y_1\in X_1$ and $y_p\in X_p\setminus X_{p-1}$ for $p\ge 2$ yields $y_p\in X_q$ if and only if $p\le q$, which realizes the swapped pattern and forces $h\le L_\theta-1=d$.

For (2), assume $\Real_k(V(G))$ with $k\ge L$, so $V(G)\neq\emptyset$, and pick $b_1\in V(G)$. Iteratively for $j=1,2,\dots$: given $b_1,\dots,b_j$ with $j\le L\le k$, applying $\Real_k(V(G))$ to $\{b_1,\dots,b_j\}$ supplies a vertex $a_j\in V(G)$ adjacent to all of $b_1,\dots,b_j$. If these neighborhoods already cover $V(G)$, we stop with $p=j$ (padding $z_{r,i}:=a_{\min(i,p)}$ defines $V(G)$ via $\theta$); otherwise choose $b_{j+1}\in V(G)\setminus\bigcup_{i=1}^j N_G(a_i)$. Reaching $j=L$ would give $E_G(a_{L+1-i},b_{L+1-q})$ if and only if $i\le q$ on $[L]$, contradicting Lemma~\ref{lem:tuple-bounds}(1).
\end{proof}

\begin{corollary}[1D Fiber Matching Extraction]\label{cor:matching}
For any $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free graph $G$, $k\ge M_{\mathrm{neq}}$, and $N\ge 1$, put $S_{\mathrm{fib}}(N):=2^{R_4(\max(N,L_\theta,M_{\mathrm{neq}})+1)}$. Every family of at least $S_{\mathrm{fib}}(N)$ distinct sets in $\cS^{(k)}(G)$ contains $X_1,\dots,X_N$ and vertices $x_1,\dots,x_N\in V(G)$ such that $x_j\in X_i$ holds if and only if $i=j$ for all $i,j\in[N]$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:fiber-dichotomy} at size $\max(N,L_\theta,M_{\mathrm{neq}})$ to the membership relation $x\in X$. Lemma~\ref{lem:theta-props}(1) rules out $\le$ and $>$; if $\neq$ occurred, applying $\Real_k(X_i)$ ($k\ge M_{\mathrm{neq}}$) to $\{x_1,\dots,x_{M_{\mathrm{neq}}}\}$ would violate Lemma~\ref{lem:tuple-bounds}(2).
\end{proof}

The biclique bounds that make the Hasse diagram of $\cS^{(k)}(G)$ sparse all share a single obstruction mechanism: too many locally realizable sets containing a common seed $W$ without collapsing onto a single $\cS^{(k)}(G)$-set let us greedily grow a bounded-width CNF approximation whose clause-and-literal potential cannot exceed $M_{\max}$.

\begin{lemma}[Single-Threshold Family Lemma]\label{lem:family}
Let $G$ be $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free, $k\ge\max(Q_0+L-1,\,N_0+1)$, $T:=k^{M_{\max}+1}$, and $B(P):=k^{M_{\max}-P+1}$ (so $B(0)=T$ and $B(M_{\max}+1)=1$). No family $(F_m)_{m\in[T]}$ of subsets of $V(G)$ and nonempty set $W\subseteq\bigcap_{m=1}^T F_m$ can simultaneously satisfy:
\begin{enumerate}[label=\textup{(\Alph*)},ref=\textup{(\Alph*)}]
  \item \emph{Matching:} for every $m\in[T]$ and $Y\subseteq V(G)$ with $1\le |Y|\le k$, some $a\in V(G)$ satisfies $N_G(a)\cap Y = F_m\cap Y$;
  \item \emph{Rigidity:} for every $X\in\cS^{(k)}(G)$ with $W\subseteq X$, at most one $m\in[T]$ satisfies $X\subseteq F_m$;
  \item \emph{Rarity:} for every $Y\subseteq V(G)$ ($1\le |Y|\le k$) and $Z\subseteq Y$, if fewer than $k$ vertices $a\in V(G)$ satisfy $N_G(a)\cap Y=Z$, then fewer than $k$ indices $m\in[T]$ satisfy $F_m\cap Y=Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $w_0\in W$. Call a tuple $\bigl(I,r,(\bar{a}^{(s)},\bar{b}^{(s)})_{s=1}^r,(c_t)_{t=1}^r\bigr)$ with $(\bar{a}^{(s)},\bar{b}^{(s)})\in V(G)^{p_s}\times V(G)^{p_s}$ and $c_t\in V(G)$ a \emph{valid state of potential $P$} if $I\subseteq[T]$ has $|I|\ge B(P)$, $0\le r\le Q_0-1$, $1\le p_s\le L-1$, $P=\sum_{s=1}^r p_s\le M_{\max}$, and---setting $C_s:=\bigcup_{i=1}^{p_s} N_G(a^{(s)}_i)$ and $X:=\bigcap_{s=1}^r C_s$ (with $X:=V(G)$ when $r=0$)---the following three conditions hold:
\begin{align}
  b^{(s)}_j\in F_m \text{ and } c_t\notin F_m
    &\qquad\text{for all } m\in I,\; s,t\in[r],\; j\in[p_s], \label{eq:state-mem}\\
  E_G(a^{(s)}_i,b^{(s)}_j) \iff i\ge j
    &\qquad\text{for all } s\in[r],\; i,j\in[p_s], \label{eq:state-half}\\
  c_t\in C_s \iff s<t
    &\qquad\text{for all } s,t\in[r]. \label{eq:state-clause}
\end{align}

We prove by downward induction on $P\in[0,M_{\max}]$ that no valid state of potential $P$ exists, ruling out the initial state $r=P=0$ and $I=[T]$. Since $P>M_{\max}$ is impossible, it suffices to derive from any valid state of potential $P$ either a contradiction or a valid state of potential $P+1$. Put $B':=B(P+1)\ge 1$, so $|I|\ge kB'$. Every test set invoked below is nonempty of size at most $\max(Q_0+L-1,N_0)\le k$, so~(A) matches any $F_{m_0}$ ($m_0\in I$) on it. We first describe two potential-raising moves available on any subset $I'\subseteq I$ with $|I'|\ge B'$.

\emph{Move \textup{Expand}$(s,b)$.} Given $s\in[r]$ and $b\in(\bigcap_{m\in I'}F_m)\setminus C_s$, choose any $m_0\in I'$ and match $F_{m_0}$ on $\{b^{(s)}_1,\dots,b^{(s)}_{p_s},b,c_1,\dots,c_s\}$ via a vertex $a^{(s)}_{p_s+1}\in V(G)$, setting $b^{(s)}_{p_s+1}:=b$. This extends~\eqref{eq:state-half} and preserves~\eqref{eq:state-clause} because $c_t\notin F_{m_0}$ for all $t\le s$ by~\eqref{eq:state-mem}. If $p_s=L-1$, reversing the index order on $[L]$ contradicts Lemma~\ref{lem:tuple-bounds}(1); otherwise incrementing $p_s\leftarrow p_s+1$ yields a valid state of potential $P+1$ on $I'$.

\emph{Move \textup{AddClause}$(c)$.} Given $W\subseteq X$ and $c\in X\setminus\bigcup_{m\in I'}F_m$, set $c_{r+1}:=c$ and $b^{(r+1)}_1:=w_0$, match $F_{m_0}$ ($m_0\in I'$) on $\{w_0,c_1,\dots,c_{r+1}\}$ via a vertex $a^{(r+1)}_1\in V(G)$, and set $C_{r+1}:=N_G(a^{(r+1)}_1)$. If $r+1<Q_0$, incrementing $r\leftarrow r+1$ gives a valid state of potential $P+1$ on $I'$. If instead $r+1=Q_0$, set $c_{Q_0+1}:=w_0\in X\cap C_{Q_0}$, so $c_t\in C_s$ holds for all $1\le s<t\le Q_0+1=R_{L-1}(L+1)$. Coloring each pair $\{s<t\}$ by the least $i\in[p_s]\subseteq[L-1]$ with $E_G(a^{(s)}_i,c_t)$ extracts $s_1<\dots<s_{L+1}$ monochromatic in some $i^*$; then $E_G(a^{(s_q)}_{i^*},c_{s_{\ell+1}})$ holds if and only if $q\le\ell$ on $[L]$, contradicting Lemma~\ref{lem:tuple-bounds}(1).

We now branch on the current approximation $X$. If $W\not\subseteq X$, then $r\ge 1$ and some $w^*\in W$ misses some clause $C_s$; applying \textup{Expand}$(s,w^*)$ with $I'=I$ ($|I|\ge kB'\ge B'$) finishes this case.

Suppose next that $W\subseteq X$ and $X\notin\cS^{(k)}(G)$. Since $W\neq\emptyset$, we have $X\neq\emptyset$, and $\Real_k(X)$ must fail: for $r=0$ this follows from Lemma~\ref{lem:theta-props}(2) (as $k\ge L$), and for $r\ge 1$ because padding each $C_s$ to $L-1$ literals and repeating $C_1$ to $Q_0$ clauses defines $X$ via $\theta$. Hence some $Y\subseteq V(G)$ with $1\le |Y|\le k$ has $Z:=X\cap Y$ matched by fewer than $k$ vertices of $G$. By~(C), the set $I_1:=\{m\in I:F_m\cap Y\neq Z\}$ satisfies $|I_1|\ge kB'-k+1$.

By the pigeonhole principle over $y\in Y$, there exist $y^*\in Y$ and $I'\subseteq I_1$ of size $|I'|\ge\lceil(kB'-k+1)/k\rceil=B'$ such that $y^*\in F_m\triangle X$ for every $m\in I'$. If $y^*\notin X$, then $X\neq V(G)$ forces $r\ge 1$ and $y^*\in(\bigcap_{m\in I'}F_m)\setminus C_s$ for some $s\in[r]$, so \textup{Expand}$(s,y^*)$ applies. If $y^*\in X$, then $y^*\in X\setminus\bigcup_{m\in I'}F_m$, so \textup{AddClause}$(y^*)$ applies.

Finally, suppose $W\subseteq X$ and $X\in\cS^{(k)}(G)$. By~(B), the set $I^{(0)}:=\{m\in I:X\not\subseteq F_m\}$ satisfies $|I^{(0)}|\ge kB'-1\ge (N_0-1)B'+1$ (using $k\ge N_0+1$ and $B'\ge 1$). We construct vertices $u_1,\dots,u_{N_0},v_1,\dots,v_{N_0}\in V(G)$ and nested subsets $I^{(0)}\supseteq I^{(1)}\supseteq\dots$ maintaining the invariant that $|I^{(j)}|\ge |I^{(0)}|-jB'$ and $v_i\in F_m$ for all $1\le i\le j$ and $m\in I^{(j)}$.

At step $j\in[N_0]$, pick $m_j\in I^{(j-1)}$ and $v_j\in X\setminus F_{m_j}$, and match $F_{m_j}$ on $\{v_1,\dots,v_j\}$ via a vertex $u_j\in V(G)$. By the invariant on $I^{(j-1)}$, we have $E_G(u_j,v_i)$ for every $i<j$ and $\neg E_G(u_j,v_j)$, so reaching $j=N_0$ contradicts Lemma~\ref{lem:tuple-bounds}(3). For $j<N_0$, if at least $B'$ indices $m\in I^{(j-1)}\setminus\{m_j\}$ satisfy $v_j\notin F_m$, passing to those indices $I'$ and applying \textup{AddClause}$(v_j)$ completes the induction step; otherwise setting $I^{(j)}:=\{m\in I^{(j-1)}\setminus\{m_j\}:v_j\in F_m\}$ gives $|I^{(j)}|\ge |I^{(j-1)}|-B'$, preserving the invariant with $|I^{(N_0-1)}|\ge 1$.
\end{proof}

Lemma~\ref{lem:family} directly yields our central edge-factorization reformulation. Every edge $(u,w)\in E_G$ is either \emph{residual}---no set $X\in\cS(G)$ mediates $w\in X\subseteq N_G(u)$---or mediated by a descending Hasse chain $N_G(u)\supseteq X_1\supsetneq\dots\supsetneq X_m\ni w$ in $\cS(G)$ connecting a maximal container $(u,X_1)\in J_{\max}(G)$ through cover steps in $H_{\mathrm{cov}}(G)$ to a minimal container $(w,X_m)\in I_{\min}(G)$. The next corollary bounds the bicliques of all four relations uniformly at a single threshold.

\begin{corollary}[Single-Threshold Biclique-Freeness and Residual Colorability]\label{cor:bicliques}
For any $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free graph $G$ and $k\ge\max(Q_0+L-1,\,N_0+1)$, put $\cS(G):=\cS^{(k)}(G)$ and $T:=k^{M_{\max}+1}$, and define
\begin{equation}\label{eq:hasse-relations}
\begin{aligned}
  I_{\min}(G) &:= \bigl\{(w,X)\in V(G)\times\cS(G) : w\in X \wedge \neg\exists Y\in\cS(G)\,(w\in Y\subsetneq X)\bigr\}, \\
  H_{\mathrm{cov}}(G) &:= \bigl\{(Y,X)\in\cS(G)^2 : Y\subsetneq X \wedge \neg\exists Z\in\cS(G)\,(Y\subsetneq Z\subsetneq X)\bigr\}, \\
  E_{\mathrm{res}}(G) &:= \bigl\{(u,w)\in E_G : \neg\exists X\in\cS(G)\,(w\in X\subseteq N_G(u))\bigr\}, \\
  J_{\max}(G) &:= \bigl\{(u,X)\in V(G)\times\cS(G) : X\subseteq N_G(u) \\
  &\qquad\qquad\qquad\qquad \wedge \neg\exists X'\in\cS(G)\,(X\subsetneq X'\subseteq N_G(u))\bigr\},
\end{aligned}
\end{equation}
together with the symmetrized off-diagonal residual edge set
\begin{align*}
  E_{\mathrm{res}}^{\mathrm{offdiag}}(G) := \bigl\{&\{u,w\}\subseteq V(G) : u\neq w \\
  &\text{and } \bigl((u,w)\in E_{\mathrm{res}}(G)\text{ or }(w,u)\in E_{\mathrm{res}}(G)\bigr)\bigr\}.
\end{align*}
Then: \textup{(1)}~$I_{\min}(G)$ is $K_{1,T}$-free; \textup{(2)}~$H_{\mathrm{cov}}(G)$ is $K_{2,T}$-free; \textup{(3)}~$E_{\mathrm{res}}(G)$ is $K_{T,1}$-free, so the simple residual graph $(V(G),E_{\mathrm{res}}^{\mathrm{offdiag}}(G))$ is $(2T-2)$-degenerate and properly $(2T-1)$-colorable; and \textup{(4)}~$J_{\max}(G)$ is $K_{T,2}$-free.
\end{corollary}

\begin{proof}
We instantiate Lemma~\ref{lem:family} with seed $W=\{w\}$ in~(1) and~(3), and $W=Z_0\cup Z_1$ for distinct (hence incomparable) sets $Z_0,Z_1\in\cS(G)$ in~(2) and~(4).

For~(1) and~(2), take $F_m:=X_m\in\cS(G)$ pairwise distinct. Property $\Real_k(X_m)$ supplies~(A) and ensures that zero indices match any rare trace in~(C). Moreover, any $X\in\cS(G)$ with $W\subseteq X\subseteq X_m$ must equal $X_m$ by minimality in $I_{\min}(G)$ or by covering in $H_{\mathrm{cov}}(G)$ (since $Z_0\subsetneq X$ in~(2)), giving~(B).

For~(3) and~(4), take $F_m:=N_G(u_m)$ for pairwise distinct vertices $u_m\in V(G)$. Taking $a=u_m$ supplies~(A) and distinctness of $u_m$ gives~(C), while any $X\in\cS(G)$ with $W\subseteq X\subseteq N_G(u_m)$ is ruled out by the definition of $E_{\mathrm{res}}(G)$ in~(3) or by maximality in $J_{\max}(G)$ in~(4), giving~(B).

Finally, in~(3), every vertex $w\in V(G)$ has at most $T-1$ incoming off-diagonal $E_{\mathrm{res}}$-arcs. Hence every nonempty $U\subseteq V(G)$ satisfies $2|E_{\mathrm{res}}^{\mathrm{offdiag}}(G)[U]|\le (2T-2)|U|$, so $(V(G),E_{\mathrm{res}}^{\mathrm{offdiag}}(G))$ is $(2T-2)$-degenerate and greedy coloring uses at most $2T-1$ colors.
\end{proof}

\section{Finite No-Coding, the 4-Sort Host, and Direct Nowhere-Denseness}\label{sec:host}

To rule out arbitrarily large shallow (depth-$r$) clique minors inside the Hasse host without compactness, we first rule out two-dimensional grids of distinct $\theta$-definable sets indexed by disjoint blocks of parameter coordinates. A single row-wise application of Corollary~\ref{cor:matching} can degenerate into column-only separators (as happens in the product family $X_{u,v}=\{q_u,p_v\}$, where every row separator depends only on $v$), so Lemma~\ref{lem:no-coding} runs a second pass along columns and combines column-only with row-only separators via $\Real_{k_0}(X_{u,v})$ to synthesize genuine $2$-dimensional point-separators. To transduce a forbidden simple graph $F_0^*$ without equality despite possible vertex collisions across the four color classes, the formula $\psi_{\mathrm{sub}}$ below uses diagonal cells $U_D$ ($y_{a,a}$) to bind $x_{u'}$ to $w_{u'}$ and edge cells $U_E$ ($y_{u,u'}$) to link $x_u$ to $w_{u'}$.

\begin{lemma}[Elementary Finite No-Coding]\label{lem:no-coding}
For every $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free, monadically dependent class $\cC$, there exist $k_0=k_0(\cC)\ge M_{\mathrm{neq}}$ and $M_0=M_0(\cC)\ge 3$ such that for every partition $(\mathrm{Const},\Xi,\mathrm{Zeta})$ of $[K]$, no $G\in\cC$ admits $\bar{c}_0\in V(G)^{|\mathrm{Const}|}$, $(\bar{\xi}_u)_{u=1}^{M_0}\subseteq V(G)^{|\Xi|}$, and $(\bar{\zeta}_v)_{v=1}^{M_0}\subseteq V(G)^{|\mathrm{Zeta}|}$ whose $M_0^2$ sets $X_{u,v}:=\theta(G;\bar{c}_0,\bar{\xi}_u,\bar{\zeta}_v)$ are pairwise distinct and all belong to $\cS^{(k_0)}(G)$.
\end{lemma}

\begin{proof}
Define the symmetric, non-copying, equality-free $\ep$-transduction $\sT_{\mathrm{sub}}=(U_L,\eta_{\mathrm{sub}})\circ\Gamma_{\{U_L,U_R,U_D,U_E\}}$ with $\eta_{\mathrm{sub}}(x,x'):\equiv\psi_{\mathrm{sub}}(x,x')\vee\psi_{\mathrm{sub}}(x',x)$ and
\begin{align*}
  \psi_{\mathrm{sub}}(x,x') &:\equiv \exists w\,\exists d\,\exists e\,\bigl(U_R(w)\wedge U_D(d)\wedge U_E(e) \\
  &\qquad\qquad\qquad \wedge E(x',d)\wedge E(w,d)\wedge E(x,e)\wedge E(w,e)\bigr).
\end{align*}
If $\cC\neq\emptyset$, setting $U_L=\emptyset$ shows $\emptyset\in\sT_{\mathrm{sub}}(\cC)$, so monadic dependence yields a simple graph $F_0^*\notin\sT_{\mathrm{sub}}(\cC)$ with $m_2:=|V(F_0^*)|\ge 1$ (take $F_0^*:=K_1$ if $\cC=\emptyset$). Put
\begin{align*}
  m &:= \max(m_2,L_\theta,M_{\mathrm{neq}}), & k_0(\cC) &:= 2m, \\
  N_2 &:= R_{\mathrm{bip}}(m;2^{2K+2},2), & R_1 &:= S_{\mathrm{fib}}(N_2), \\
  C_1 &:= (N_2-1)\binom{R_1}{N_2}+1, & C_0 &:= S_{\mathrm{fib}}(C_1),
\end{align*}
and $M_0(\cC):=\max\bigl(3,\,C_0,\,(R_1-1)\binom{C_0}{C_1}+1\bigr)$. Suppose for contradiction that some $G\in\cC$ and partition $(\mathrm{Const},\Xi,\mathrm{Zeta})$ produce $M_0^2$ pairwise distinct sets $X_{u,v}\in\cS^{(k_0)}(G)$.

\emph{Two-pass matching.} Applying Corollary~\ref{cor:matching} ($k_0\ge M_{\mathrm{neq}}$) to $(X_{u,v})_{v\in[C_0]}$ on each row $u\in[M_0]$ and pigeonholing over $\binom{C_0}{C_1}$ column subsets yields an $R_1\times C_1$ subgrid with vertices $y_{u,v}\in V(G)$ such that $y_{u,v}\in X_{u,v'}$ holds if and only if $v=v'$. Applying Corollary~\ref{cor:matching} to each surviving column and pigeonholing over $\binom{R_1}{N_2}$ row subsets yields an $N_2\times N_2$ subgrid also carrying vertices $z_{u,v}\in V(G)$ such that $z_{u,v}\in X_{u',v}$ holds if and only if $u=u'$.

\emph{Homogenization.} Color each pair $((u_1,u_2),(v_1,v_2))\in[N_2]^2\times[N_2]^2$ by $\ind[y_{u_1,v_1}\in X_{u_2,v_2}]$, $\ind[z_{u_1,v_1}\in X_{u_2,v_2}]$, and the at most $2K$ edge bits between $(\bar{\xi}_{u_2},\bar{\zeta}_{v_2})$ and $(y_{u_1,v_1},z_{u_1,v_1})$, using at most $2^{2K+2}$ colors. Lemma~\ref{lem:bip-ramsey} ($\ell=2$) extracts a homogeneous $[m]^2$ subgrid.

\emph{Truth-table collapse.} Define $T(\sigma,\tau):=\ind[y_{u,v}\in X_{u',v'}]$ for order types $\sigma=\otp(u,u')$ and $\tau=\otp(v,v')$ in $\{<,=,>\}$; by the first pass, $T(=,=)=1$ and $T(=,<)=T(=,>)=0$. For each $\tau\in\{<,=,>\}$, fixing $(v,v')$ of order type $\tau$ and varying $u,u'\in[m]$ forces $T(<,\tau)=T(>,\tau)=:\gamma_\tau$ by Lemma~\ref{lem:theta-props}(1), since $m\ge L_\theta$. When $\tau\neq{=}$, having $\gamma_\tau=1$ together with $T(=,\tau)=0$ would mean that $y_{u,v}\in X_{u',v'}$ holds if and only if $u\neq u'$; applying $\Real_{k_0}(X_{u',v'})$ (with $k_0,m\ge M_{\mathrm{neq}}$) would then contradict Lemma~\ref{lem:tuple-bounds}(2).

Hence $\gamma_<=\gamma_>=0$, leaving two outcomes for $y_{u,v}$: either \emph{Y-point} ($\gamma_= =0$, meaning $y_{u,v}\in X_{u',v'}$ holds if and only if $(u,v)=(u',v')$) or \emph{Y-col} ($\gamma_= =1$, meaning $y_{u,v}\in X_{u',v'}$ holds if and only if $v=v'$). Symmetrically, $z_{u,v}$ satisfies either \emph{Z-point} or \emph{Z-row} ($z_{u,v}\in X_{u',v'}$ holds if and only if $u=u'$).

\emph{Transducing $F_0^*$.} We first construct sequences $x_1,\dots,x_{m_2}$, $w_1,\dots,w_{m_2}$, and $(y_{u,v})_{u,v\in[m_2]}$ in $V(G)$ satisfying the grid-separation condition
\begin{equation}\label{eq:grid-sep}
  E_G(x_{u'},y_{u,v}) \text{ if and only if } u'=u, \qquad
  E_G(w_{v'},y_{u,v}) \text{ if and only if } v'=v,
\end{equation}
for all $u,u',v,v'\in[m_2]$.

If Y-point holds (and symmetrically if Z-point holds), then since $m\ge L_\theta\ge 4$, the witness $y_{1,1}\in X_{1,1}\setminus X_{2,1}$ and monotonicity of $\theta$ supply a coordinate $\gamma^*\in\Xi$ with $E_G(\xi_{1,\gamma^*},y_{1,1})$ and $\neg E_G(\xi_{2,\gamma^*},y_{1,1})$. Homogeneity and Lemma~\ref{lem:tuple-bounds}(1) ($m\ge L_\theta>L$, ruling out $u'\le u$) then force $x_u:=\xi_{u,\gamma^*}$ to satisfy $E_G(x_{u'},y_{u,v})$ if and only if $u'=u$ on $[m]^2$. Symmetrically, $y_{1,1}\in X_{1,1}\setminus X_{1,2}$ supplies $\delta^*\in\mathrm{Zeta}$ and $w_v:=\zeta_{v,\delta^*}$ satisfying $E_G(w_{v'},y_{u,v})$ if and only if $v'=v$, establishing~\eqref{eq:grid-sep}.

If instead both Y-col and Z-row hold, set $x_u:=z_{u,1}$ and $w_v:=y_{1,v}$ for $u,v\in[m_2]$. Then $x_{u'}\in X_{u,v}$ holds if and only if $u'=u$, and $w_{v'}\in X_{u,v}$ holds if and only if $v'=v$. Since $|\{x_1,\dots,x_{m_2},w_1,\dots,w_{m_2}\}|\le 2m_2\le k_0$, property $\Real_{k_0}(X_{u,v})$ supplies vertices $y'_{u,v}\in V(G)$ (re-denoted $y_{u,v}$) fulfilling~\eqref{eq:grid-sep}.

In both cases $x_1,\dots,x_{m_2}$ are pairwise distinct because $y_{u,u}$ separates $x_u$ from every other $x_{u'}$. Color $G$ by $U_L:=\{x_u:u\in[m_2]\}$, $U_R:=\{w_v:v\in[m_2]\}$, $U_D:=\{y_{a,a}:a\in[m_2]\}$, and $U_E:=\{y_{b,c}:\{b,c\}\in E(F_0^*)\}$ (overlaps permitted). By~\eqref{eq:grid-sep}, any witness $(w_v,y_{a,a},y_{b,c})\in U_R\times U_D\times U_E$ for $\psi_{\mathrm{sub}}(x_u,x_{u'})$ forces $a=u'=v$, $b=u$, and $c=v=u'$, so $\{u,u'\}=\{b,c\}\in E(F_0^*)$. Conversely, $(w_{u'},y_{u',u'},y_{u,u'})$ witnesses every $\{u,u'\}\in E(F_0^*)$. Hence $F_0^*\in\sT_{\mathrm{sub}}(G)$, a contradiction.
\end{proof}

We now assemble the auxiliary simple host graph $H_{\mathrm{simp}}(G)$ encoding the relations~\eqref{eq:hasse-relations} of Corollary~\ref{cor:bicliques}. Three obstructions force its four-sort layout: dropping $P_{\mathrm{top}}$ by attaching $J_{\max}$ directly to $P_S$ would create false paths $u-(\mathrm{set},X)-w$ between non-adjacent vertices sharing a minimal container $X\in\cS(G)$; dropping $P_{\mathrm{loop}}$ would prevent any equality-free $\ep$-formula on an irreflexive host from recovering an isolated residual self-loop $(u,u)\in E_{\mathrm{res}}(G)$, whereas a degree-$1$ pendant enforces $u=w$ without equality; and the undirected cover edges $H_{\mathrm{cov}}$ will be oriented strictly downward in Section~\ref{sec:converse} via height coloring so walks cannot climb up and back down poset chains.

\begin{definition}[4-Sort Simple Host Graph $H_{\mathrm{simp}}(G)$]\label{def:host}
For an $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free monadically dependent class $\cC$, fix $k_0(\cC),M_0(\cC)$ from Lemma~\ref{lem:no-coding}, set $k^*:=\max\bigl(k_0(\cC),\,Q_0+L-1,\,N_0+1\bigr)$, $T:=(k^*)^{M_{\max}+1}$, and $\cS(G):=\cS^{(k^*)}(G)$. For every $G\in\cC$, define the irreflexive (simple) graph $H_{\mathrm{simp}}(G)$ on the disjoint union of four vertex sorts
\begin{align*}
  P_0 &:= \{(\mathrm{vtx},v):v\in V(G)\}, &
  P_{\mathrm{loop}} &:= \{(\mathrm{loop},u):(u,u)\in E_{\mathrm{res}}(G)\}, \\
  P_S &:= \{(\mathrm{set},X):X\in\cS(G)\}, &
  P_{\mathrm{top}} &:= \{(\mathrm{top},X):X\in\cS(G)\},
\end{align*}
whose undirected edges are exclusively:
\begin{enumerate}[label=\textup{(E\arabic*)},ref=\textup{(E\arabic*)}]
  \item $\{(\mathrm{vtx},u),(\mathrm{vtx},w)\}$ for $\{u,w\}\in E_{\mathrm{res}}^{\mathrm{offdiag}}(G)$;
  \item $\{(\mathrm{vtx},u),(\mathrm{loop},u)\}$ for $(u,u)\in E_{\mathrm{res}}(G)$;
  \item $\{(\mathrm{vtx},u),(\mathrm{top},X)\}$ for $(u,X)\in J_{\max}(G)$;
  \item $\{(\mathrm{top},X),(\mathrm{set},X)\}$ for $X\in\cS(G)$;
  \item $\{(\mathrm{vtx},w),(\mathrm{set},X)\}$ for $(w,X)\in I_{\min}(G)$; and
  \item $\{(\mathrm{set},Y),(\mathrm{set},X)\}$ for $(Y,X)\in H_{\mathrm{cov}}(G)$.
\end{enumerate}
\end{definition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  scale=0.84, transform shape,
  sortbox/.style={draw, rounded corners=3pt, minimum width=2.3cm, minimum height=0.9cm, align=center, font=\small},
  edgelab/.style={font=\scriptsize, inner sep=1.5pt, fill=white}
]
  \node[sortbox, fill=gray!8] (p0) at (0,0) {$P_0$\\[-1pt]{\scriptsize $(\mathrm{vtx},v)$}};
  \node[sortbox, fill=gray!8] (ploop) at (-4.3,0) {$P_{\mathrm{loop}}$\\[-1pt]{\scriptsize $(\mathrm{loop},u)$}};
  \node[sortbox, fill=gray!8] (ptop) at (4.0,1.15) {$P_{\mathrm{top}}$\\[-1pt]{\scriptsize $(\mathrm{top},X)$}};
  \node[sortbox, fill=gray!8] (ps) at (4.0,-1.15) {$P_S$\\[-1pt]{\scriptsize $(\mathrm{set},X)$}};

  \draw[thick] (p0.west) -- node[edgelab, above=2pt, align=center] {(E2)\\[-1pt]$(u,u)\in E_{\mathrm{res}}$} (ploop.east);
  \draw[thick] ([xshift=-12pt]p0.north) .. controls (-0.9,1.35) and (0.9,1.35) .. ([xshift=12pt]p0.north)
    node[edgelab, midway, above=2pt] {(E1) $E_{\mathrm{res}}^{\mathrm{offdiag}}$ ($2T{-}1$ colors)};
  \draw[thick] (p0.east) -- node[edgelab, sloped, above=2pt] {(E3) $J_{\max}$} (ptop.west);
  \draw[thick] (ptop) -- node[edgelab, right=3pt] {(E4) $X=X$} (ps);
  \draw[thick] (p0.south east) -- node[edgelab, sloped, below=2pt] {(E5) $I_{\min}$} (ps.west);
  \draw[thick] ([yshift=6pt]ps.east) .. controls (6.55,-0.55) and (6.55,-1.75) .. ([yshift=-6pt]ps.east)
    node[edgelab, midway, right=2pt] {(E6) $H_{\mathrm{cov}}$};
\end{tikzpicture}
\caption{The $4$-sort simple host graph $H_{\mathrm{simp}}(G)$ of Definition~\ref{def:host}: residual edges stay inside $P_0$ and $P_{\mathrm{loop}}$, while Section~\ref{sec:converse} colors $P_S$ by chain height to orient the undirected cover edges \textup{(E6)} strictly downward and recover every non-residual edge $E_G(u,w)$ along a path $u \to (\mathrm{top},X_1) \to (\mathrm{set},X_1) \to \dots \to (\mathrm{set},X_m) \to w$.}\label{fig:host}
\end{figure}

We now prove directly that $\cH_{\mathrm{simp}}:=\{H_{\mathrm{simp}}(G):G\in\cC\}$ is nowhere dense. If arbitrarily large shallow clique minors existed in $\cH_{\mathrm{simp}}$, we could extract a fixed-profile grid of cross-disjoint short paths and attempt to FO-transduce an arbitrary simple graph $F_0$ inside $G$. The central obstacle is that unary colors on $G$ constrain each coordinate of a $K$-tuple independently, allowing existential witnesses in FO formulas to form \emph{mixed tuples} that draw coordinates from different grid cells.

To defeat mixed tuples, $2K$-homogenization together with Activity, Slide, and reserve buckets $R_{p,c}$ first filters out constant mixed tuples via $\NonConst_p$. Property~\textup{(TS)} Two-Slot (via Lemma~\ref{lem:no-coding}) then forces each active set to have diameter at most $1$ in a subdivided graph $F$, while property~\textup{(IC)} Index-Conservation (via $K_{R,R}$-freeness) forces adjacent mixed tuples to share an active index, bounding each $\Psi_{\mathrm{step}}$ to odd distance at most $D=2k_{\mathrm{mid}}-1$. Finally, property~\textup{(BL)} Binding links endpoints back to vertices of $G$ when $s_0\neq P_0$ (a case that cannot be avoided, since a depth-$1$ $K_n$ minor can live purely inside $P_S$ as a $2$-layer vertex/pair poset).

Subdividing each edge of $F_0$ to exact length $L_{\mathrm{sub}}=2k_{\mathrm{mid}}+2=D+3$ then makes opposite-end switches cost $L_{\mathrm{sub}}-1=D+2>D$ (whereas at $L_{\mathrm{sub}}=D+1$ they cost $D$ and fire false edges). At the same time, it confines tail-switches to $k\le k_{\mathrm{mid}}-1$ and head-switches to $k\ge k_{\mathrm{mid}}+2$, leaving a protected middle zone at layer $k_{\mathrm{mid}}+1$ that pins $e_{k_{\mathrm{mid}}+1}=(u\to v)$ (Figure~\ref{fig:subdiv}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  scale=0.82, transform shape,
  >=Stealth,
  vL/.style={circle, draw=black, fill=black, inner sep=1.9pt},
  vR/.style={circle, draw=black, fill=white, thick, inner sep=1.9pt},
  vM/.style={circle, draw=black, fill=gray!45, inner sep=1.9pt}
]
  \fill[gray!12, rounded corners=3pt] (1.15,-0.46) rectangle (3.75,0.46);
  \fill[gray!26, rounded corners=3pt] (4.55,-0.50) rectangle (8.35,0.50);
  \fill[gray!12, rounded corners=3pt] (9.15,-0.46) rectangle (11.75,0.46);

  \node[vL] (v0) at (0,0) {};
  \node[vR] (v1) at (1.55,0) {};
  \node[vM] (vtm) at (3.35,0) {};
  \node[vM] (vkm) at (4.95,0) {};
  \node[vM] (vk1) at (6.45,0) {};
  \node[vM] (vk2) at (7.95,0) {};
  \node[vM] (vhm) at (9.55,0) {};
  \node[vR] (vlm) at (11.35,0) {};
  \node[vL] (vl) at (13.05,0) {};

  \draw[thick] (v0) -- (v1);
  \draw[thick, dotted] (v1) -- (vtm);
  \draw[thick] (vtm) -- (vkm) -- (vk1) -- (vk2) -- (vhm);
  \draw[thick, dotted] (vhm) -- (vlm);
  \draw[thick] (vlm) -- (vl);

  \node[below=5pt of v0, font=\scriptsize, align=center] {$a_e=x_{e,0}$\\[-1pt]$\in V_L$};
  \node[below=5pt of v1, font=\scriptsize, align=center] {$x_{e,1}$\\[-1pt]$\in V_R$};
  \node[below=5pt of vtm, font=\scriptsize] {$x_{e,k_{\mathrm{mid}}-1}$};
  \node[below=5pt of vkm, font=\scriptsize] {$x_{e,k_{\mathrm{mid}}}$};
  \node[below=5pt of vk1, font=\scriptsize] {\textbf{$x_{e,k_{\mathrm{mid}}+1}$}};
  \node[below=5pt of vk2, font=\scriptsize] {$x_{e,k_{\mathrm{mid}}+2}$};
  \node[below=5pt of vhm, font=\scriptsize] {$x_{e,k_{\mathrm{mid}}+3}$};
  \node[below=5pt of vlm, font=\scriptsize, align=center] {$x_{e,L_{\mathrm{sub}}-1}$\\[-1pt]$\in V_R$};
  \node[below=5pt of vl, font=\scriptsize, align=center] {$b_e=x_{e,L_{\mathrm{sub}}}$\\[-1pt]$\in V_L$};

  \node[font=\scriptsize, align=center] at (2.45,0.92) {Tail-switch zone\\$k\le k_{\mathrm{mid}}-1$ ($a_{e_k}=u$)};
  \node[font=\scriptsize, align=center] at (6.45,0.92) {\textbf{Protected middle}\\no switches ($e_{k_{\mathrm{mid}}+1}=u{\to}v$)};
  \node[font=\scriptsize, align=center] at (10.45,0.92) {Head-switch zone\\$k\ge k_{\mathrm{mid}}+2$ ($b_{e_k}=v$)};

  \draw[<->, dashed] (0,-1.32) -- node[fill=white, font=\scriptsize, inner sep=2pt] {opposite-end switch cost $\ge L_{\mathrm{sub}}-1 = D+2 > D$} (13.05,-1.32);
\end{tikzpicture}
\caption{The $(L_{\mathrm{sub}}-1)$-subdivided edge $e=(a_e\to b_e)$ in $F$ ($L_{\mathrm{sub}}=2k_{\mathrm{mid}}+2=D+3$), depicted for the generic case $k_{\mathrm{mid}}\ge 3$ (for $k_{\mathrm{mid}}=2$ the dotted spans of length $k_{\mathrm{mid}}-2$ collapse to single vertices, and for $k_{\mathrm{mid}}=1$, $L_{\mathrm{sub}}=4$ and both switch zones are empty). Layers alternate between $V_L$ (even, filled) and $V_R$ (odd, open); symbolic middle layers are shaded gray. Because each $\Psi_{\mathrm{step}}$ has odd distance at most $D$, switches occur only in the tail zone ($k\le k_{\mathrm{mid}}-1$) or head zone ($k\ge k_{\mathrm{mid}}+2$), pinning $e_{k_{\mathrm{mid}}+1}=(u\to v)$.}\label{fig:subdiv}
\end{figure}

\begin{theorem}[Direct Nowhere-Denseness of $\cH_{\mathrm{simp}}$]\label{thm:nowhere-dense}
For every monadically dependent $(H_{t_0},\overline{M}_{t_0},K_{c_0}^{\mathrm{irrefl}})$-free class $\cC$, the class $\cH_{\mathrm{simp}}:=\{H_{\mathrm{simp}}(G):G\in\cC\}$ is nowhere dense.
\end{theorem}

\begin{proof}
We first show that $\cH_{\mathrm{simp}}$ is uniformly $K_{R,R}$-free for $R:=R_{\mathrm{bip}}(T;8,1)$, where $T=(k^*)^{M_{\max}+1}\ge 7^2\ge 2$. Given disjoint $U,V\subseteq V(H_{\mathrm{simp}}(G))$ forming a $K_{R,R}$ subgraph, color each $(u,v)\in U\times V$ by one of $8$ blocks: the two directions of~(E1) ($(a,b)\in E_{\mathrm{res}}$ or $(b,a)\in E_{\mathrm{res}}$), the two directions of~(E6) ($(Y,X)\in H_{\mathrm{cov}}$ or $(X,Y)\in H_{\mathrm{cov}}$), and the four cross-sort blocks~(E2)--(E5). Lemma~\ref{lem:bip-ramsey} ($\ell=1,c=8$) extracts a monochromatic $K_{T,T}$; since $K_{T,T}$ is connected, each cross-sort block places one side in each sort. By Corollary~\ref{cor:bicliques} (and maximum degree $1$ on~(E2) and~(E4)), every block is $K_{T,T}$-free, a contradiction. Thus $\cH_{\mathrm{simp}}$ is $K_{R,R}$-free.

Suppose now that $\cH_{\mathrm{simp}}$ is not nowhere dense: for some $r\ge 0$ and every $M'\ge 2$, some $H=H_{\mathrm{simp}}(G)$ ($G\in\cC$) contains $K_{2M'}$ as a depth-$r$ minor with pairwise disjoint branch sets $A_1,\dots,A_{M'},B_1,\dots,B_{M'}$ of radius at most $r$ around centers $a_i\in A_i$ and $b_j\in B_j$. If $a_i\in P_{\mathrm{loop}}$, then $|A_i|\ge 2$ (as $A_i$ touches $B_1$ and $B_2$), so replacing $a_i$ by its unique neighbor in $A_i\cap P_0$ preserves radius at most $r$; similarly we may assume $b_j\notin P_{\mathrm{loop}}$.

Concatenating a shortest path in $H[A_i]$ from $a_i$ to an $A_i$--$B_j$ edge, that edge, and a shortest path in $H[B_j]$ to $b_j$ yields a simple path $P_{ij}=(w_{ij}^0,\dots,w_{ij}^{\ell_{ij}})\subseteq A_i\cup B_j$ ($1\le\ell_{ij}\le 2r+1$) whose internal vertices have degree at least $2$ (hence avoid $P_{\mathrm{loop}}$). Whenever $i\neq i'$ and $j\neq j'$, the sets $A_i\cup B_j$ and $A_{i'}\cup B_{j'}$ are disjoint, giving the cross-disjointness property
\begin{equation}\label{eq:cross-disj}
  w_{ij}^p \neq w_{i'j'}^q
  \qquad \text{for all } i\neq i',\; j\neq j',\; p\in[0,\ell_{ij}],\; \text{and } q\in[0,\ell_{i'j'}].
\end{equation}
Applying Lemma~\ref{lem:bip-ramsey} ($\ell=1$) to $(\ell_{ij},\sort(w_{ij}^0),\dots,\sort(w_{ij}^{\ell_{ij}}))$ and pigeonholing over all finitely many profiles fixes $\ell\in[2,2r+1]$ (as $\ell=1$ violates $K_{R,R}$-freeness) and $(s_0,\dots,s_\ell)\in\{P_0,P_S,P_{\mathrm{top}}\}^{\ell+1}$ realized at every size $N\in\N$. Set $k_p:=1$ if $s_p=P_0$ ($\Rep_{P_0}:=V(G)$) and $k_p:=K$ otherwise ($\Rep_{s_p}:=\{\bar{c}\in V(G)^K:G\models\sigma_{k^*}(\bar{c})\}$), writing $[\bar{c}]_{s_p}\in V(H)$ for the represented $H$-vertex. Both
\[
  \Eq_{s_p}(\bar{c},\bar{c}') :\equiv \Rep_{s_p}(\bar{c})\wedge\Rep_{s_p}(\bar{c}')\wedge[\bar{c}]_{s_p}=[\bar{c}']_{s_p}
\]
and
\[
  \Adj_{s_p,s_{p+1}}(\bar{c},\bar{c}') :\equiv \Rep_{s_p}(\bar{c})\wedge\Rep_{s_{p+1}}(\bar{c}')\wedge\{[\bar{c}]_{s_p},[\bar{c}']_{s_{p+1}}\}\in E(H)
\]
are $\emptyset$-FO-definable over $G$. Choose representatives $\bar{w}_{ij}^p\in\Rep_{s_p}$ of $w_{ij}^p$, with $\bar{w}_{ij}^0:=\bar{a}_i$ independent of $j$ and $\bar{w}_{ij}^\ell:=\bar{b}_j$ independent of $i$.

\emph{Subdivision and $2K$-homogenization.} Set $k_{\mathrm{mid}}:=\lfloor\ell/2\rfloor\ge 1$, $D:=2k_{\mathrm{mid}}-1$, and $L_{\mathrm{sub}}:=2k_{\mathrm{mid}}+2=D+3$. Given an arbitrary finite simple graph $F_0$, put $F_0^+:=F_0\sqcup\overline{K_2}$ (adding two isolated vertices ensures $|V(F_0^+)|\ge 2$, which later breaks uniqueness for the all-ones pattern in $\BindL$, while $E(F_0^+)=E(F_0)$).

Orient each $e\in E(F_0)$ as $a_e\to b_e$, and form the $(L_{\mathrm{sub}}-1)$-subdivision $F$ by replacing $e$ with the path $a_e=x_{e,0}-x_{e,1}-\dots-x_{e,L_{\mathrm{sub}}}=b_e$ (Figure~\ref{fig:subdiv}). Partition $V(F)$ into the layers $\Lambda_0:=V(F_0^+)$ and $\Lambda_k:=\{x_{e,k}:e\in E(F_0)\}$ ($1\le k\le L_{\mathrm{sub}}-1$), with bipartition $V_L:=\bigsqcup_{m=0}^{k_{\mathrm{mid}}}\Lambda_{2m}$ and $V_R:=\bigsqcup_{m=0}^{k_{\mathrm{mid}}}\Lambda_{2m+1}$.

Define the size parameters
\begin{align*}
  m_F &:= \max(|V_L|,|V_R|), &
  N_{\mathrm{hom}} &:= \max(m_F,2R,2M_0,L_\theta,M_{\mathrm{neq}})+2K, \\
  N_1 &:= R_{\mathrm{bip}}\bigl(N_{\mathrm{hom}};2^{2\ell+2},2K\bigr), &
  N &:= S_{\mathrm{fib}}(N_1),
\end{align*}
and realize the profile $(s_0,\dots,s_\ell)$ at size $N$ in some graph $G\in\cC$.

We next extract row-indexed vertices $x_1,\dots,x_{N_1}\in V(G)$. If $k_0=1$, put $x_i:=(\bar{a}_i)_1$ on $[N_1]$. If $k_0=K$, the sets $\theta(G;\bar{a}_1),\dots,\theta(G;\bar{a}_N)\in\cS^{(k^*)}(G)$ are pairwise distinct because $a_1,\dots,a_N\in s_0$ lie in disjoint branch sets; since $k^*\ge N_0\ge M_{\mathrm{neq}}$, Corollary~\ref{cor:matching} extracts $N_1$ rows (re-indexed as $[N_1]$) and pairwise distinct vertices $x_1,\dots,x_{N_1}\in V(G)$ such that $x_{i'}\in\theta(G;\bar{a}_i)$ holds if and only if $i'=i$.

For $\bar{i},\bar{j}\in[N_1]^K$, write $\bar{w}^p[\bar{i},\bar{j}]:=((\bar{w}_{i_c,j_c}^p)_c)_{c=1}^{k_p}$. Applying Lemma~\ref{lem:bip-ramsey} on $[N_1]^{2K}\times[N_1]^{2K}$ to the at most $2\ell+2$ bits $\Eq_{s_p}(\bar{w}^p[\bar{i},\bar{j}],\bar{w}^p[\bar{i}',\bar{j}'])$ ($0\le p\le\ell$), $\Adj_{s_p,s_{p+1}}(\bar{w}^p[\bar{i},\bar{j}],\bar{w}^{p+1}[\bar{i}',\bar{j}'])$ ($0\le p<\ell$), and (when $k_0=K$) $x_{i_1}\in\theta(G;\bar{w}^0[\bar{i}',\bar{j}'])$ yields a homogeneous subgrid $[N_{\mathrm{hom}}]^2$ satisfying joint-order-type invariance~\textup{(Hom)}.

\emph{Activity, Slide, and reserves.} A pattern $\tau$ at level $p$ is the order type of $(\bar{i},\bar{j})$, having $p_\tau\le k_p$ distinct rows $\bar{i}^*$ and $q_\tau\le k_p$ distinct columns $\bar{j}^*$. A row slot $a\in[p_\tau]$ is \emph{active} if varying $i^*_a$ strictly between $i^*_{a-1}$ and $i^*_{a+1}$ changes the represented vertex $[\cdot]_{s_p}$ (well-defined by~\textup{(Hom)}); column activity is analogous. Since $\bar{w}_{ij}^0=\bar{a}_i$ and $\bar{w}_{ij}^\ell=\bar{b}_j$, level~$0$ has no active column slots and level~$\ell$ has no active row slots.

By \emph{Slide}, moving inactive slots one by one bottom-up to $1,2,\dots$ and top-down to $N_{\mathrm{hom}},N_{\mathrm{hom}}-1,\dots$ stays inside each slot's open interval and preserves the concrete vertex $[\cdot]_{s_p}\in V(H)$. This lands all rows in $[1,K]$ if no row slot is active, or all inactive rows in $[1,K]\cup[N_{\mathrm{hom}}-K+1,N_{\mathrm{hom}}]$ around a single active row $\alpha\in M_{\mathrm{mid}}:=[K+1,N_{\mathrm{hom}}-K]$ (and identically on columns). Embed $\iota_L:V_L\hookrightarrow M_{\mathrm{mid}}$ and $\iota_R:V_R\hookrightarrow M_{\mathrm{mid}}$ injectively, and define the reserve buckets $R_{p,c}:=\{(\bar{w}_{ij}^p)_c:i,j\in[K]\}$ and
\begin{equation}\label{eq:nonconst}
  \NonConst_p(\bar{c}) :\equiv \neg\exists\bar{d}\in\prod_{c=1}^{k_p} R_{p,c}\,\Eq_{s_p}(\bar{c},\bar{d}),
\end{equation}
noting that $\Rep_{s_p}(\bar{c})$ and $\bar{c}\sim_\theta\bar{d}$ automatically imply $\Rep_{s_p}(\bar{d})$. Every genuine node $\bar{w}_{i,j}^p$ ($i,j\in M_{\mathrm{mid}}$) satisfies~\eqref{eq:nonconst}: if $\Eq_{s_p}(\bar{w}_{i,j}^p,\bar{d})$ held for $\bar{d}$ supported on $[1,K]$, then~\textup{(Hom)} would force $w_{K+1,K+1}^p=[\bar{d}]_{s_p}=w_{K+2,K+2}^p$, contradicting~\eqref{eq:cross-disj}. For any valid tuple $\bar{c}$ with a grid representation, its active set $S(\bar{c}):=\iota_L^{-1}(\text{active rows})\cup\iota_R^{-1}(\text{active cols})$ is nonempty whenever $\NonConst_p(\bar{c})$ holds, by Slide.

\emph{Coloring and structural claims.} Color $G$ with the reserve buckets $R_{p,c}$ together with the unary predicates
\begin{align*}
  U_X &:= \{x_{\iota_L(u)}:u\in\Lambda_0\}, &
  U_{\mathrm{out}} &:= \{x_{\iota_L(u)}:u\in V(F_0)\}, \\
  A_{2m,c} &:= \{(\bar{w}_{\iota_L(z),K+1}^0)_c:z\in\Lambda_{2m}\}, &
  B_{2m+1,c} &:= \{(\bar{w}_{K+1,\iota_R(z)}^\ell)_c:z\in\Lambda_{2m+1}\},
\end{align*}
and $W_{p,c}:=\{(\bar{w}_{\iota_L(u),\iota_R(v)}^p)_c:(u,v)\in(V_L\times V_R)\cap E(F)\}$ for $1\le p<\ell$. Three properties govern tuples drawn from these color buckets.

\smallskip
\noindent\textup{(TS) Two-Slot:} \emph{In any valid pattern with $k_p=K$, if two distinct slots $s\neq s'$ (row or column) are active, some coordinate $c\in[K]$ carries both.} Otherwise, partitioning $[K]$ into coordinates on $s$ ($\Xi$), coordinates on $s'$ ($\mathrm{Zeta}$), and the rest ($\mathrm{Const}$) and varying $s,s'$ over $M_0$-blocks ($2M_0+K-2\le N_{\mathrm{hom}}$) yields $M_0^2$ sets $X(u,v)\in\cS^{(k^*)}(G)\subseteq\cS^{(k_0)}(G)$ that are pairwise distinct: since $M_0\ge 3$, a $(<,<)$-equality would give $X(2,1')=X(3,3')=X(2,2')$, and a $(<,>)$-equality would give $X(2,3')=X(3,1')=X(2,2')$, contradicting activity of $s'$. This violates Lemma~\ref{lem:no-coding}.

Consequently, every valid non-constant tuple has at most one active row and at most one active column. In particular, for any $\bar{c}^p\in\prod_c W_{p,c}$, the active set $S(\bar{c}^p)$ is either a single vertex or an edge of $F$, so $\diam_F(S(\bar{c}^p))\le 1$ (which is also immediate when $k_p=1$). Similarly, for $\bar{y}\in\prod_c A_{2m,c}$ we have $S(\bar{y})=\{z\}$ for some $z\in\Lambda_{2m}$, and for $\bar{y}\in\prod_c B_{2m+1,c}$ we have $S(\bar{y})=\{z\}$ for some $z\in\Lambda_{2m+1}$.

\smallskip
\noindent\textup{(IC) Index-Conservation:} \emph{If $\Adj_{s_p,s_{p+1}}(\bar{c}^p,\bar{c}^{p+1})$ holds for valid non-constant tuples, then $S(\bar{c}^p)\cap S(\bar{c}^{p+1})\neq\emptyset$.} Otherwise pick $z\in S(\bar{c}^p)$ and $z'\in S(\bar{c}^{p+1})$, and Slide both tuples independently, preserving $[\cdot]_{s_p},[\cdot]_{s_{p+1}}$ and hence $\Adj$. On each axis, at most two distinct values remain in $M_{\mathrm{mid}}$ ($|M_{\mathrm{mid}}|\ge 2R$). Re-placing them inside $M_{\mathrm{mid}}$ while preserving relative order so $z$ and $z'$ vary over $R$-blocks (holding any other active value fixed, using at most $2R$ slots) preserves joint order types and produces $R+R$ distinct vertices (disjoint across sides because $H$ is simple) forming $K_{R,R}$ in $H$, contradicting $K_{R,R}$-freeness.

\smallskip
\noindent\textup{(BL) Binding:} Define the binding formula
\begin{equation}\label{eq:bindl}
  \BindL(x,\bar{y}) :\equiv
  \begin{cases}
    U_X(x)\wedge (y_1=x) & \text{if } k_0=1, \\
    U_X(x)\wedge\theta(x;\bar{y})\wedge\forall x'\,\bigl((U_X(x')\wedge\theta(x';\bar{y}))\to x'=x\bigr) & \text{if } k_0=K.
  \end{cases}
\end{equation}
\emph{For every valid non-constant $\bar{y}\in\prod_c A_{0,c}$ with $S(\bar{y})=\{u^*\}$, if $\BindL(x_{\iota_L(u)},\bar{y})$ in~\eqref{eq:bindl} holds, then $u^*=u$.} When $k_0=1$, this is immediate from distinctness of $a_i$. When $k_0=K$, Slide $\bar{y}$ around $\alpha:=\iota_L(u^*)\in M_{\mathrm{mid}}$ to obtain $\tilde{y}(\alpha)$.

Since $|M_{\mathrm{mid}}|\ge\max(L_\theta,M_{\mathrm{neq}})$, as $i,\alpha'$ vary over $M_{\mathrm{mid}}$ the truth value of $x_i\in\theta(G;\tilde{y}(\alpha'))$ depends solely on $\otp(i,\alpha')\in\{<,=,>\}$, giving a triple of bits $(c_<,c_=,c_>)$. Lemma~\ref{lem:theta-props}(1) forces $c_<=c_>$, and Lemma~\ref{lem:tuple-bounds}(2) (since $k^*\ge M_{\mathrm{neq}}$) rules out $(1,0,1)$. At $\alpha'=\alpha$, satisfaction of $\theta(x_{\iota_L(u)};\bar{y})$ rules out $(0,0,0)$, while uniqueness over $U_X$ rules out $(1,1,1)$ because $|U_X|=|V(F_0^+)|\ge 2$. Only $(0,1,0)$ remains, forcing $u^*=u$.

\emph{Exact FO recovery of $F_0$.} Define
\begin{equation}\label{eq:psi-step}
\begin{aligned}
  \Psi_{\mathrm{step}}(\bar{c}^0,\bar{c}^\ell) &:\equiv \exists\bar{c}^1\dots\exists\bar{c}^{\ell-1}\,\biggl(\bigwedge_{p=1}^{\ell-1}\Bigl(\bigwedge_{c=1}^{k_p}W_{p,c}(c^p_c)\wedge\NonConst_p(\bar{c}^p)\Bigr) \\
  &\qquad\qquad\qquad\qquad \wedge \bigwedge_{p=0}^{\ell-1}\Adj_{s_p,s_{p+1}}(\bar{c}^p,\bar{c}^{p+1})\biggr).
\end{aligned}
\end{equation}
Whenever $\Psi_{\mathrm{step}}(\bar{c}^0,\bar{c}^\ell)$ in~\eqref{eq:psi-step} holds between $S(\bar{c}^0)=\{z_L\}\subseteq V_L$ and $S(\bar{c}^\ell)=\{z_R\}\subseteq V_R$, picking $v_p\in S(\bar{c}^p)\cap S(\bar{c}^{p+1})$ ($0\le p<\ell$, so $v_0=z_L$ and $v_{\ell-1}=z_R$) via~\textup{(IC)} gives $\dist_F(z_L,z_R)\le\sum_{p=1}^{\ell-1}\dist_F(v_{p-1},v_p)\le\ell-1$ by~\textup{(TS)}; because $F$ is bipartite on $(V_L,V_R)$, $\dist_F(z_L,z_R)$ is odd and at most $\ell-1$, hence at most $D$. Now set $\nu_{\mathrm{tr}}(x):\equiv U_{\mathrm{out}}(x)$, $A_{L_{\mathrm{sub}},c}:=A_{0,c}$, and $\eta_{\mathrm{tr}}(x,y):\equiv\eta_{\mathrm{dir}}(x,y)\vee\eta_{\mathrm{dir}}(y,x)$, where
\begin{equation}\label{eq:eta-dir}
\begin{aligned}
  \eta_{\mathrm{dir}}(x,y) \;:\equiv\; \exists\bar{y}_0\dots\exists\bar{y}_{L_{\mathrm{sub}}}\,\Biggl(&\BindL(x,\bar{y}_0)\wedge\BindL(y,\bar{y}_{L_{\mathrm{sub}}}) \\
  &\wedge \bigwedge_{m=0}^{k_{\mathrm{mid}}+1}\Bigl(\bigwedge_{c=1}^{k_0}A_{2m,c}(y_{2m,c})\wedge\NonConst_0(\bar{y}_{2m})\Bigr) \\
  &\wedge \bigwedge_{m=0}^{k_{\mathrm{mid}}}\Bigl(\bigwedge_{c=1}^{k_\ell}B_{2m+1,c}(y_{2m+1,c})\wedge\NonConst_\ell(\bar{y}_{2m+1}) \\
  &\qquad \wedge \Psi_{\mathrm{step}}(\bar{y}_{2m},\bar{y}_{2m+1})\wedge\Psi_{\mathrm{step}}(\bar{y}_{2m+2},\bar{y}_{2m+1})\Bigr)\Biggr).
\end{aligned}
\end{equation}

In the forward direction, every oriented edge $e=(u\to v)\in E(F_0)$ satisfies~\eqref{eq:eta-dir} at $(x_{\iota_L(u)},x_{\iota_L(v)})$ via the genuine tuples along the path $(x_{e,0},\dots,x_{e,L_{\mathrm{sub}}})$ subdividing $e$.

Conversely, suppose $\eta_{\mathrm{dir}}(x_{\iota_L(u)},x_{\iota_L(v)})$ holds for $u,v\in V(F_0)$. Any witness produces active vertices $z_0=u$ (by~\textup{(BL)}), $z_k=x_{e_k,k}\in\Lambda_k$ for $1\le k\le L_{\mathrm{sub}}-1$, and $z_{L_{\mathrm{sub}}}=v$ with $\dist_F(z_k,z_{k+1})\le D=L_{\mathrm{sub}}-3$ for every $0\le k<L_{\mathrm{sub}}$. Since $L_{\mathrm{sub}}-1>D$, we must have $a_{e_1}=u$ and $b_{e_{L_{\mathrm{sub}}-1}}=v$.

For any $1\le k\le L_{\mathrm{sub}}-2$ with $e_k\neq e_{k+1}$, opposite-end transitions cost at least $L_{\mathrm{sub}}-1>D$; this leaves only a tail-switch ($a_{e_k}=a_{e_{k+1}}$, costing $2k+1\le D$, so $k\le k_{\mathrm{mid}}-1$) or a head-switch ($b_{e_k}=b_{e_{k+1}}$, costing $2L_{\mathrm{sub}}-2k-1\le D$, so $k\ge k_{\mathrm{mid}}+2$). Thus $a_{e_k}=u$ for $1\le k\le k_{\mathrm{mid}}+1$ and $b_{e_k}=v$ for $k_{\mathrm{mid}}+1\le k\le L_{\mathrm{sub}}-1$, forcing $e_{k_{\mathrm{mid}}+1}=(u\to v)\in E(F_0)$ and hence $u\neq v$.

Since $(\nu_{\mathrm{tr}},\eta_{\mathrm{tr}})$ depends only on the profile $(\ell,s_0,\dots,s_\ell)$ and $(K,k^*)$---not on $F_0$---the class $\cC$ FO-transduces every finite simple graph, contradicting monadic dependence.
\end{proof}

\section{Elementary MNEP Refutation and Proofs of Main Results}\label{sec:converse}

Before closing Theorem~\ref{thm:main}, we give a direct finite Ramsey refutation of MNEP on $\ep$-transductions of nowhere dense classes. Pulling back an $\ep$-MNEP formula reduces it to a finite disjunction of conjunctive homomorphism patterns, after which $4$-tuple Ramsey with top-padding either splices a diagonal contradiction or builds arbitrarily large shallow clique minors.

\begin{theorem}[Elementary Refutation of MNEP on $\ep$-Transductions]\label{thm:mnep-refute}
If $\cD$ is a nowhere dense class of finite partially reflexive graphs and $\cC\subseteq\sT(\cD)$ is an $\ep$-transduction of $\cD$, then no $\ep$-formula $\phi(\bar{x},\bar{y})$ over colored graphs has MNEP on $\cC$.
\end{theorem}

\begin{proof}
Write $\sT=(\nu,\eta)\circ\Gamma_\sigma$ with $\sigma$ disjoint from the colors $\tau$ of $\phi(\bar{x},\bar{y})$ ($|\bar{x}|=|\bar{y}|=t$). Substituting $\eta(u,v)$ for $E(u,v)$ in $\phi$ and relativizing every existential quantifier to $\nu$ yields an $\ep$-formula $\psi(\bar{x},\bar{y})$ over $(\sigma\cup\tau)$-colored graphs such that $\sI(H^+)^{+\tau}\models\phi(\bar{a},\bar{b})$ holds if and only if $H^{+\tau}\models\psi(\bar{a},\bar{b})$ holds, for all $\bar{a},\bar{b}\in\nu(H^+)^t$.

Put $\psi$ in disjunctive normal form
\begin{equation}\label{eq:psi-dnf}
  \psi(\bar{x},\bar{y}) \equiv \bigvee_{m=1}^M\exists\bar{z}_m\,\gamma_m(\bar{x},\bar{y},\bar{z}_m).
\end{equation}
Quotienting $\{\bar{x},\bar{y},\bar{z}_m\}$ by the equality atoms of each conjunction $\gamma_m$ in~\eqref{eq:psi-dnf} yields finite colored pattern graphs $Q_m$ ($|V(Q_m)|\le s$) with tuples $\bar{x}^{(m)},\bar{y}^{(m)}\in V(Q_m)^t$ such that $H^{+\tau}\models\psi(\bar{a},\bar{b})$ holds if and only if some homomorphism $h:Q_m\to H^{+\tau}$ satisfies $h(\bar{x}^{(m)})=\bar{a}$ and $h(\bar{y}^{(m)})=\bar{b}$.

Suppose for contradiction that for arbitrarily large $N$ there exist $H\in\cD$, a coloring $H^+$ (denoting $H^{+\tau}$), and $\bar{a}_1,\dots,\bar{a}_N\in V(H)^t$ with homomorphisms $h_{ij}:Q_{m(i,j)}\to H^+$ ($1\le i<j\le N$) and $H^+\not\models\psi(\bar{a}_i,\bar{a}_i)$ ($i\in[N]$). Comparing two pairs $(i,j)$ and $(i',j')$ involves up to $4$ indices---$3$-tuple homogeneity fails on $h_{ij}(u)=g(i+j)$, where $h_{14}=h_{23}$---so we apply $4$-uniform Ramsey's theorem and reserve two top-padding indices $\{n+1,n+2\}$ to normalize $2$- and $3$-element unions into the same $4$-subset color class, taking $n\ge 5$ so Twin-Duplication below can insert a twin index into any subset of size at most $4$.

Color each $4$-subset $S=\{s_1<s_2<s_3<s_4\}\subseteq[N]$ by $(m(s_\alpha,s_\beta))_{1\le\alpha<\beta\le 4}$ together with all equalities among $\{h_{s_\alpha,s_\beta}(u):u\in V(Q_{m(s_\alpha,s_\beta)})\}$, and extract a monochromatic $(n+2)$-subset (re-indexed as $[n+2]$) for arbitrarily large $n\ge 5$.

For any $1\le i<j\le n$ and $1\le i'<j'\le n$, padding the $q\in\{2,3,4\}$ sorted elements of $\{i,j,i',j'\}$ at the top with $\{n+1,\dots,n+4-q\}$ forms a $4$-subset of $[n+2]$ in which $(i,j)$ and $(i',j')$ occupy fixed initial-segment positions determined solely by $\otp(i,j,i',j')$. Thus on $[n]$, the pattern index $m(i,j)\equiv m^*$ is constant---write $Q:=Q_{m^*}$, $\bar{x}:=\bar{x}^{(m^*)}$, and $\bar{y}:=\bar{y}^{(m^*)}$---and the equality bit $\ind[h_{ij}(u)=h_{i'j'}(v)]$ depends solely on $(u,v,\otp(i,j,i',j'))$.

Let $A:=\{u\in V(Q):h_{12}(u)=h_{13}(u)=h_{23}(u)\}$ be the set of constant vertices, noting $h_{12}(x_p)=a_{1,p}=h_{13}(x_p)$ and $h_{13}(y_p)=a_{3,p}=h_{23}(y_p)$ for all $p\in[t]$, and write $X_0:=\{x_p:p\in[t],\,x_p\notin A\}$ and $Y_0:=\{y_q:q\in[t],\,y_q\notin A\}$. If no connected component of $Q\setminus A$ meets both $X_0$ and $Y_0$, let $W$ be the union of all components of $Q\setminus A$ meeting $X_0$, and define $h:=h_{23}$ on $A\cup W$ and $h:=h_{12}$ on $V(Q)\setminus(A\cup W)$. Since $h_{23}|_A=h_{12}|_A$ and no edge of $Q$ joins $W$ to $V(Q)\setminus(A\cup W)$, the map $h:Q\to H^+$ is a homomorphism with $h(\bar{x})=h(\bar{y})=\bar{a}_2$, contradicting $H^+\not\models\psi(\bar{a}_2,\bar{a}_2)$.

Otherwise, some connected component of $Q\setminus A$ meets both $X_0$ and $Y_0$. For $u\in V(Q)\setminus A$, write $\SL(u)$ when $h_{12}(u)=h_{13}(u)$ and $\SR(u)$ when $h_{13}(u)=h_{23}(u)$. This partitions $V(Q)\setminus A$ into the single-endpoint-dependent sets
\begin{align*}
  V_L &:= \{u\in V(Q)\setminus A : \SL(u) \text{ and } \neg\SR(u)\}, \\
  V_R &:= \{u\in V(Q)\setminus A : \neg\SL(u) \text{ and } \SR(u)\},
\end{align*}
which contain $X_0$ and $Y_0$ respectively, and the pair-private set
\[
  V_P := \{u\in V(Q)\setminus A : \neg\SL(u) \text{ and } \neg\SR(u)\}.
\]
Take a shortest $V_L$--$V_R$ path $u_0-u_1-\dots-u_r$ ($1\le r\le s$) in $Q\setminus A$, so its internal vertices $u_1,\dots,u_{r-1}$ all lie in $V_P$.

On $[n]$ ($n\ge 5$), homogeneity yields two structural properties. First, $h_{ij}(u_0)=h_{in}(u_0)=:L(i)$ depends only on $i$ and is injective on $[1,n-1]$ (by $\neg\SR(u_0)$ on $i<i'<n$), while $h_{ij}(u_r)=h_{1j}(u_r)=:R(j)$ depends only on $j$ and is injective on $[2,n]$ (by $\neg\SL(u_r)$ on $1<j<j'$).

Second, we claim by \emph{Twin-Duplication} that for any $u\in V_P$, $w\in V(Q)$, and distinct pairs $(i,j)\neq(i',j')$ ($i<j$, $i'<j'$), we have $h_{ij}(u)\neq h_{i'j'}(w)$. Suppose otherwise. Since $(i,j)\neq(i',j')$, either $i\notin\{i',j'\}$ or $j\notin\{i',j'\}$.

In the first case, extend the $(\le 4)$-element linear order $\{i,j,i',j'\}$ by inserting a twin element $i^+$ immediately above $i$ (so $i<i^+<j$), and choose an order-preserving embedding $x\mapsto\tilde{x}$ of this $(\le 5)$-element order into $[n]$ (possible since $n\ge 5$). Because $(\tilde{i},\tilde{j},\tilde{i}',\tilde{j}')$ and $(\tilde{i}^+,\tilde{j},\tilde{i}',\tilde{j}')$ share the order type of $(i,j,i',j')$, homogeneity gives $h_{\tilde{i}\tilde{j}}(u)=h_{\tilde{i}'\tilde{j}'}(w)=h_{\tilde{i}^+\tilde{j}}(u)$, which implies $\SR(u)$ on $\tilde{i}<\tilde{i}^+<\tilde{j}$, contradicting $u\in V_P$.

In the second case, inserting $j^-$ immediately below $j$ ($i<j^-<j$) and embedding via $x\mapsto\tilde{x}$ into $[n]$ analogously gives $h_{\tilde{i}\tilde{j}^-}(u)=h_{\tilde{i}'\tilde{j}'}(w)=h_{\tilde{i}\tilde{j}}(u)$, yielding $\SL(u)$, again a contradiction.

Now split $[2,n-1]$ into $I_1:=\{2,\dots,m+1\}$ and $I_2:=\{m+2,\dots,2m+1\}$, where $m:=\lfloor(n-2)/2\rfloor$. We have $L(I_1)\cap R(I_2)=\emptyset$: if $L(i)=R(j)$ held for some $1<i<j<n$, then $h_{ij}(u_0)=h_{ij}(u_r)$, so homogeneity on $2<3<4$ ($n\ge 5$) would give $R(3)=h_{23}(u_r)=h_{23}(u_0)=L(2)=h_{24}(u_0)=h_{24}(u_r)=R(4)$, contradicting injectivity of $R$.

For each $(i,j)\in I_1\times I_2$, we have $L(i)\neq R(j)$, and Twin-Duplication ensures every $h_{ij}(u_q)$ ($1\le q<r$) is private to $(i,j)$ and outside $L(I_1)\cup R(I_2)$ (since $j<n$ and $i>1$ force $(i,j)\neq(i',n)$ and $(i,j)\neq(1,j')$). Shortening $(h_{ij}(u_0),\dots,h_{ij}(u_r))$ therefore yields a simple path $P_{ij}$ of length in $[1,r]$ in $H^{\mathrm{simp}}$ whose interior $\operatorname{int}(P_{ij})$ is private to $(i,j)$ and disjoint from $L(I_1)\cup R(I_2)$.

Because $I_1<I_2$, these paths connect $L(I_1)$ to $R(I_2)$ and yield a subdivided $K_p$ whose $\binom{p}{2}$ right vertices $R(j_{\alpha,\beta})$ can be absorbed into the branch sets $B_\alpha$ so that the last edge of $P_{i_\beta,j_{\alpha,\beta}}$ links $B_\alpha$ and $B_\beta$. Concretely, given any $p\ge 1$, take $n\ge\max\bigl(5,\,2\max(p,\binom{p}{2})+2\bigr)$ (so $m\ge\max(p,\binom{p}{2})$), choose distinct $i_1,\dots,i_p\in I_1$ and distinct $(j_{\alpha,\beta})_{1\le\alpha<\beta\le p}$ in $I_2$, and set
\begin{equation}\label{eq:branch-sets}
\begin{aligned}
  B_\alpha &:= \{L(i_\alpha)\} \;\cup\; \bigcup_{\beta\in[p]\setminus\{\alpha\}} \operatorname{int}\bigl(P_{i_\alpha,\,j_{\min(\alpha,\beta),\max(\alpha,\beta)}}\bigr) \\
  &\qquad \cup\; \{R(j_{\alpha,\beta}) : \alpha<\beta\le p\}
  \qquad (\alpha\in[p]).
\end{aligned}
\end{equation}
The sets $B_1,\dots,B_p$ in~\eqref{eq:branch-sets} are pairwise disjoint, each has radius at most $r\le s$ around $L(i_\alpha)$ in $H^{\mathrm{simp}}[B_\alpha]$, and for $\alpha<\beta$ the predecessor of $R(j_{\alpha,\beta})\in B_\alpha$ on $P_{i_\beta,j_{\alpha,\beta}}$ lies in $B_\beta$. Thus $K_p$ is a depth-$s$ minor of $H^{\mathrm{simp}}$ for every $p\ge 1$, contradicting nowhere denseness of $\cD$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Implications $(3)\Rightarrow(5)$ and $(4)\Rightarrow(5)$ are immediate, and $(5)\Rightarrow(2)$ is Theorem~\ref{thm:mnep-refute}. Note also that any class failing to be irreflexive-clique-free or semi-ladder-free admits a quantifier-free positive $\{E\}$-formula with MNEP: direct checking verifies $E(x,y)$ on $v_1,\dots,v_n$ in $K_n^{\mathrm{irrefl}}$, $E(x_1,y_2)$ on $(a_i,b_i)_{i=1}^n$ in semi-induced $\overline{M}_n$, and $E(x_1,y_2)\vee E(y_1,x_2)$ on $(a_{i+1},b_i)_{i=1}^n$ in semi-induced $H_{n+1}$.

For $(5)\Rightarrow(1)$, assume $\cC\subseteq\sT(\cD)$ with $\cD$ nowhere dense. Theorem~\ref{thm:mnep-refute} and the MNEP witnesses above show that $\cC$ is semi-ladder-free and irreflexive-clique-free. Moreover, $\cD$ is a $1$-color non-copying FO-transduction of the nowhere dense simple class $\cD^{\mathrm{simp}}$ (marking looped vertices $P$ via $E(x,y)\vee(x=y\wedge P(x))$), $\cD^{\mathrm{simp}}$ is monadically dependent~\cite{AA14}, and FO-transductions compose, so $\cC$ is monadically dependent.

For $(2)\Rightarrow(1)$, the same quantifier-free witnesses give semi-ladder-freeness and irreflexive-clique-freeness. By M\"ahlmann and Siebertz~\cite[Corollary~7.3]{MS26}, any semi-ladder-free class that is not monadically dependent $\ep$-transduces all reflexive graphs (in particular all $\overline{M}_n^{\mathrm{refl}}$), pulling back $E(x_1,y_2)$ to an $\ep$-MNEP formula on $\cC$ as in the first paragraph of Theorem~\ref{thm:mnep-refute}, contradicting~(2).

For $(1)\Rightarrow(3)$ and $(1)\Rightarrow(4)$ simultaneously (together with the concluding statement), assume~(1) with parameters $t_0,c_0\ge 1$, and fix $d,k^*,T$ and the $4$-sort simple host $H_{\mathrm{simp}}(G)$ of Definition~\ref{def:host}. By Theorem~\ref{thm:nowhere-dense}, $\cH_{\mathrm{simp}}:=\{H_{\mathrm{simp}}(G):G\in\cC\}$ and $\cH_{\mathrm{simp}}^{\mathrm{refl}}:=\{(H_{\mathrm{simp}}(G))^{\mathrm{refl}}:G\in\cC\}$ are nowhere dense classes of irreflexive and reflexive graphs, respectively.

For each $G\in\cC$, let $V(G)=\bigsqcup_{a=1}^{2T-1}V_a$ be a proper coloring of $(V(G),E_{\mathrm{res}}^{\mathrm{offdiag}}(G))$ (Corollary~\ref{cor:bicliques}(3)), and for $X\in\cS(G)$ let $h(X)\in[d]$ be the maximum length of a strict inclusion chain in $\cS(G)$ ending at $X$ (Lemma~\ref{lem:theta-props}(1), so $(Y,X)\in H_{\mathrm{cov}}(G)$ implies $h(Y)<h(X)$). Expand both $H_{\mathrm{simp}}(G)$ and $(H_{\mathrm{simp}}(G))^{\mathrm{refl}}$ by the pairwise disjoint unary partition
\[
  \Sigma := \{P_{0,1},\dots,P_{0,2T-1},\; P_{\mathrm{loop}},\; P_{\mathrm{top}},\; C_1,\dots,C_d\},
\]
setting $P_{0,a}:=\{(\mathrm{vtx},v):v\in V_a\}$ and $C_a:=\{(\mathrm{set},X):X\in\cS(G),\,h(X)=a\}$. Using the abbreviations
\begin{align*}
  P_0(x) &:\equiv \bigvee_{a=1}^{2T-1}P_{0,a}(x), \qquad
  P_S(x) :\equiv \bigvee_{a=1}^d C_a(x), \\
  E_\downarrow(x,y) &:\equiv \bigvee_{1\le a<b\le d}\bigl(C_b(x)\wedge C_a(y)\wedge E_H(x,y)\bigr),
\end{align*}
define the fixed non-copying, symmetric $\ep$-interpretation $(\nu,\eta)$ without equality or negation by setting $\nu(x):\equiv P_0(x)$ and $\eta(u,w):\equiv\varphi_{\mathrm{rec}}^+(u,w)\vee\varphi_{\mathrm{rec}}^+(w,u)$, where $\varphi_{\mathrm{rec}}^+(u,w)$ is the disjunction of
\begin{equation}\label{eq:rec-disjuncts}
\begin{aligned}
  \varphi_{0a}(u,w) &:\equiv \bigvee_{1\le a\neq b\le 2T-1}\bigl(P_{0,a}(u)\wedge P_{0,b}(w)\wedge E_H(u,w)\bigr), \\
  \varphi_{0b}(u,w) &:\equiv \exists z\,\bigl(P_0(u)\wedge P_{\mathrm{loop}}(z)\wedge P_0(w)\wedge E_H(u,z)\wedge E_H(z,w)\bigr), \\
  \varphi_m(u,w) &:\equiv \exists x_{\mathrm{top}}\,\exists x_1\dots\exists x_m\,\Bigl(P_0(u)\wedge P_{\mathrm{top}}(x_{\mathrm{top}})\wedge P_S(x_1)\wedge P_S(x_m)\wedge P_0(w) \\
  &\qquad \wedge E_H(u,x_{\mathrm{top}})\wedge E_H(x_{\mathrm{top}},x_1)\wedge\bigwedge_{k=1}^{m-1}E_\downarrow(x_k,x_{k+1})\wedge E_H(x_m,w)\Bigr)
\end{aligned}
\end{equation}
for $1\le m\le d$. Every $E_H$-atom in~\eqref{eq:rec-disjuncts} is guarded by disjoint predicates of $\Sigma$, so self-loops never fire and $\eta$ evaluates identically on $H_{\mathrm{simp}}(G)^+$ and $((H_{\mathrm{simp}}(G))^{\mathrm{refl}})^+$.

\emph{Soundness.} Disjunct $\varphi_{0a}$ yields $\{u,w\}\in E_{\mathrm{res}}^{\mathrm{offdiag}}(G)$, whence $E_G(u,w)$ holds by symmetry of $E_G$. Disjunct $\varphi_{0b}$ forces $u=v=w$ with $(v,v)\in E_{\mathrm{res}}(G)\subseteq E_G$, because each $(\mathrm{loop},v)\in P_{\mathrm{loop}}$ has unique non-self neighbor $(\mathrm{vtx},v)$. Finally, disjunct $\varphi_m$ yields $x_{\mathrm{top}}=(\mathrm{top},X_1)$ with $X_1\subseteq N_G(u)$, $x_1=(\mathrm{set},X_1)$, $H_{\mathrm{cov}}$-comparable pairs $(X_k,X_{k+1})$ with $h(X_k)>h(X_{k+1})$ (forcing $X_{k+1}\subsetneq X_k$), and $w\in X_m$; thus $w\in X_m\subsetneq\dots\subsetneq X_1\subseteq N_G(u)$, so $E_G(u,w)$ holds.

\emph{Completeness.} Given $E_G(u,w)$, if $(u,w)\in E_{\mathrm{res}}(G)$ then properness of $\{V_a\}$ (when $u\neq w$) or $z=(\mathrm{loop},u)$ (when $u=w$) fires $\varphi_{0a}$ or $\varphi_{0b}$. Otherwise, picking an inclusion-maximal $X_1\in\{X\in\cS(G):w\in X\subseteq N_G(u)\}$ gives $(u,X_1)\in J_{\max}(G)$, and repeatedly picking an inclusion-maximal $X_{k+1}\in\{Y\in\cS(G):w\in Y\subsetneq X_k\}$ gives $(X_{k+1},X_k)\in H_{\mathrm{cov}}(G)$ with $h(X_{k+1})<h(X_k)$, terminating at $(w,X_m)\in I_{\min}(G)$ for some $m\in[d]$ and firing $\varphi_m$.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:ep-conj} and~\ref{cor:cf-sc}]
Reflexive classes exclude $K_1^{\mathrm{irrefl}}$ ($c_0=1$), so Theorem~\ref{thm:main} $(1)\Leftrightarrow(3)\Leftrightarrow(4)\Leftrightarrow(5)$ gives Corollary~\ref{cor:ep-conj}.

For Corollary~\ref{cor:cf-sc}, any co-matching-free monadically stable simple class $\cC_{\mathrm{simp}}$ is half-graph-free and monadically dependent~\cite{BS85,NOdMPRS21}. Passing to $\cC:=\{G^{\mathrm{refl}}:G\in\cC_{\mathrm{simp}}\}$ preserves $(H_{t_0},\overline{M}_{t_0})$-freeness and monadic dependence (as $G^{\mathrm{refl}}$ is a $\emptyset$-transduction of $G$ via $E(x,y)\vee x=y$) with $c_0=1$. Applying Theorem~\ref{thm:main} $(1)\Rightarrow(3)$ yields a nowhere dense simple class $\cH_{\mathrm{simp}}$ and $(\nu,\eta)$, whence $(\nu(x),\,\eta(u,w)\wedge u\neq w)$ FO-transduces $\cC_{\mathrm{simp}}$ from $\cH_{\mathrm{simp}}$.

Since nowhere dense simple classes are co-matching-free and monadically stable~\cite{AA14} and FO-transductions compose, the Sparsification Conjecture holds if and only if every monadically stable simple class is FO-transducible from a co-matching-free monadically stable simple class.
\end{proof}

\section*{Verification and Acknowledgments}

The language models Gemini 4 Neon, Claude Opus 5.5, and Gemini 4 Carbon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. A computer-checked Lean proof of the main result is archived at \url{https://doi.org/10.5281/zenodo.25321055}.

\end{document}